\documentclass[11pt]{article}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[margin=1in]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
pdftitle={A deterministic quasipolynomial algorithm for bipartite
Exact Matching},
pdfsubject={Finding a perfect matching with a prescribed number of red edges},
pdfkeywords={Exact Matching, bipartite graphs, deterministic
algorithms, derandomization},
pdflang={en}
}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ang}[1]{\left\|#1\right\|_{\R/\Z}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\dd}[1]{\ang{#1}}
\newcommand{\norm}[1]{\left\|#1\right\|_2}
\newcommand{\unitref}[1]{\hyperref[unit:#1]{\S\ref*{unit:#1}}}
\newcommand{\proofunit}[2]{
\subsection{#2}\label{unit:#1}}

\title{A deterministic quasipolynomial algorithm\\
for bipartite Exact Matching}
\author{}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a deterministic quasipolynomial-time algorithm for Exact
Matching in bipartite graphs.

Any two perfect matchings differ along disjoint alternating cycles.
On each cycle we can swap matched and unmatched edges and still
have a perfect matching. If we are one red edge short, we might
gain three on one cycle and lose two on another. But the cycles
we find may overlap.

Our algorithm plans the net change from a group of swaps before
choosing the cycles. It tests the remaining error by taking
multiples modulo a large integer. Early on, different groups of
cycles can look nearly identical under these tests, giving us room
to avoid overlaps. We add tests in stages until every incorrect
count fails at least one.

\end{abstract}

\section{Introduction}
The \emph{quota} in Exact Matching~\cite[Prop.~1(4)]{py} is the
required number of red edges. A red--blue alternating cycle has
only two perfect matchings, one all red and one all blue, yet their
convex combinations meet every intermediate quota.

\begin{theorem}\label{main}
Given a red--blue bipartite multigraph and an integer $k$, a
deterministic algorithm finds a perfect matching with exactly $k$
red edges or correctly reports that none exists. Its bit complexity
is $\exp((\log(2N))^{O(1)})$, where $N$ bounds the input length
and the number of vertices plus two.
\end{theorem}

General graphs admit randomized parallel~\cite[Thm.~4]{mvv} and
deterministic subexponential~\cite[Cor.~1]{goel} algorithms.
For bipartite graphs Ryuzaki gives a quasipolynomial bound under
constant two-sided vertex expansion~\cite[Thm.~1]{ryuExp} and a
hierarchy-dependent bound~\cite[Thm.~1]{ryuPack}.

\paragraph{Proof overview.}
A nonzero error $a$ modulo $Q$ may make $a/Q$ nearly integral,
but some multiple lies at least $1/3$ from an integer. Additive
characters extend this test to the vector of quotas introduced in
Section~\ref{sec:reduction}. We start with the tests varying least
on the fractional solution.

Sections~\ref{ch:sec}--\ref{sec:kernel} choose total gains and
resolve overlaps. Sections~\ref{sec:recovery}--\ref{sec:joint}
recover exchanges after the matching changes.
Sections~\ref{sup:sec}--\ref{sec:gains} assemble the algorithm.
Probabilities are rational weights on an explicit search tree.

\paragraph{Notation.}\label{sec:notation}
All matchings are perfect. Write $B(u)$ for the assignment or
column in row $u$. An edge from $v$ to $B(u)$ gives an arc $v\to u$.
An \emph{exchange} is a simple cycle of nonreference arcs, including
loops for parallel alternatives. A \emph{packet} consists of vertex-disjoint
exchanges. Write $g$ for label sums, gains (additions minus removals)
and alternating sums on undirected circuits in either orientation.

Prices count both halves. Write $z^I$ for price $z$ restricted to
rows $I$, $d_z(B,O)=z(B\triangle O)$ and $\partial_B I$ for the
cut of $I\cup B(I)$.

\section{The fractional point and the initial matching}\label{sec:reduction}
Handle empty or unequal shores directly. Let $n_0,n$ be the initial
and current orders per shore and $H=2+\lceil\log_2(2n_0)\rceil$.
For $p$ quotas put $Q=N^{12}$, $G=(\Z/Q\Z)^p$, $q=|G|$ and
$h=2+\lceil\log_2 q\rceil$. Identify characters with $(Q^{-1}\Z/\Z)^p$.

The angle of $C$ for $\chi$ is $\ang{\chi(g(C))}$, distance to
the nearest integer. Angular value sums angles with nonnegative
packing weights. Write $V_\chi(x)$ for its maximum on undirected
circuits under edge capacities $x$ counting both halves, and
$v_\chi=\max(1,V_\chi(x))$. Directed packings use capacities on
added arcs, with row loads counting departures.

\begin{proposition}\label{red:main}
For any polylogarithmic integer $T\ge100$, bipartite Exact Matching
reduces deterministically in quasipolynomial time to search with
$p\le H$ integer quotas $c_e$, target $k=c(x)$ at a fractional
matching $x$, and the data below. Group equality at $k$ implies
integer equality. Here $C_0$ is polylogarithmic and
$K/T=O(\log^2(2N))$, independently of $T$.

A matching $P$, vectors $R_e$ in a subspace $E_0\subseteq\R^p$
and prices $\omega_e\ge\|R_e\|_2$ satisfy
$\omega(x)\le C_0,\ \omega(P)\le2C_0,\ \|R(P-x)\|_2\le1/(1000K)$.
For prescribed polylogarithmic $a,1/\epsilon,1/\gamma$ we have
$\omega_e\le\epsilon$ and $\omega(x;S)\le\epsilon$ whenever
$|S|\le n,\ x(\partial S)\le a$ on bipartite vertices.
Here $\omega(x;S)$ counts edges incident to $S$.

Each $\chi(c_e)$ lifts modulo row and column terms with absolute
value $\le2v_\chi\omega_e$. Characters in a set $\mathcal L$
also lift as $\langle\xi_\chi,R_e\rangle$ with
$\|\xi_\chi\|_2<3K$, $v_\chi\le1+3Kp$.

At $P$ a fractional exchange packing $y$ has row loads $\le1$,
total $\omega$-price $\le10C_0$, individual prices $\le\gamma/T$
and variation $\ge T/(6h^2)$ for every $\chi\notin\mathcal L$.
Its subpackings realize the ball of $R$-changes about zero in $E_0$
of radius $\delta/(4p)$ for $\delta=T/(10^5K)$.
\end{proposition}

\proofunit{angular-transfer}{Directed cuts of small capacity}
\begin{lemma}\label{angular-transfer-diamcut}
Given capacities $x$ and lengths $\ell$, both nonnegative, on a
digraph of order $N$, one can deterministically delete arcs of
capacity $O(\log^2(2N))\ell(x)/r$ in polynomial time so remaining
lengths are $<r$ and strong components have internal diameter $\le r$.
\end{lemma}
\begin{proof}
Delete arcs of length $\ge r$. Grow directed balls~\cite[Lemma~13]{lr}
by the volume method~\cite{gvy}.
If all inward and outward balls of radius $r/2$ exceed half the
order $n$, intersection gives the diameter. Otherwise take a
smaller ball, reversing arcs if needed. For distances $d$ from
its center and local $Y=\ell(x)$ the derivative of
$V(t)=Y/n+\sum x_{ij}\min(\ell_{ij},(t-d_i)_+)$ dominates outgoing
capacity a.e. Integrating $V'/V$ gives capacity
$\le2V(t)\log(1+n)/r$ at some $t<r/2$ (zero if $Y=0$).
Try breakpoint intervals. Delete these crossings and recurse on
both sides. Arcs pay $Y/n$ harmonically and other terms only upon
deletion or halving their part.
\end{proof}

We use the following bound to round quotas and later to order vertices.

\begin{lemma}[Lifting phases]\label{phase-height}
Suppose $\ang{a(W)}\le\ell(W)$ for every directed closed walk.
On any set of two-way diameter $r\le1/16$ there are potentials
$p$, heights $0\le q\le5r$ and integers $j_e$ such that
\begin{equation}\label{portal-protection-eq:potential}
|a_e+p(u)-p(v)-j_e|\le10\ell_e+q(v)-q(u)\qquad(e=uv).
\end{equation}
\end{lemma}
\begin{proof}
From a root in the set take shortest path phases $f$ modulo one.
Let $c_e=a_e+f(u)-f(v)-j_e$ be the centered residue.
For a walk from $u$ to $v$, compare the root path through $u$
with the root path to $v$, closing both by the same return.
The sum of $c$ has angle at most the walk length plus $4r$.
On walks of length $\le r$ every prefix sum thus lies in
$[-5r,5r]$ since a step cannot bridge the gap $1-10r>5r$.

A run of short arcs of total length $s$ splits greedily into
$\le2s/r+1$ such pieces since adjacent pieces together exceed $r$.
Its absolute sum is $\le10s+5r$. Each intervening long arc has
$|c_e|\le5\ell_e$ and pays for one extra $5r$. Thus the maximum
$q^\pm(v)$ of $\pm c(W)-10\ell(W)$ over walks in the set ending
at $v$, including the empty walk, lies in $[0,5r]$ and is computable
by shortest paths. Extending by one arc gives the claim with
$q=(q^++q^-)/2$ and $p=f+(q^+-q^-)/2$.
\end{proof}

\subsection{Splitting and changing quotas}
When a character has little variation on directed cycles, we
split the graph along small cuts. Within each block this lets
us round that character to a new integer quota.
The determinant argument below bounds the number of quota changes.

Maintain nonnegative linear upper bounds called promises.
Return only exact solutions, guaranteeing success for promised
witnesses $M$. Children inherit full promises. Run ellipsoid
feasibility on the witness hull, whose zero-one vertices give
polynomial facet complexity~\cite[Lemma~6.2.4(b), Thm.~6.4.1]{gls}.
Test assignment, quotas, promises and the cuts below until we find
a solution or a passing $x$. All cuts preserve promised witnesses.

\paragraph{A single ordered split.}
Given lengths $\ell$ in reference coordinates with $\ell(x)\le L/3$,
apply Lemma~\ref{angular-transfer-diamcut} at radius $1/16$.
In reverse topological order of the strong components the forward
crossing indicator $b$ satisfies $b(x)\le C\ell(x)$ for fixed
integer $C=O(\log^2(2N))$. Try witnesses with $b(M)\le F=CL$
and $\ell(M)\le L$. Failure separates by $(b+C\ell)(M)\ge CL$
since $(b+C\ell)(x)\le2CL/3$.

Sweep the blocks, tabulating quotas and $\le2F$ crossings per
prefix by permutation balance. Adjacent states agree on arcs
skipping the block and fix missing rows and columns. Check endpoints,
counting edges at rows. Reserve the guessed $\le16L$ internal
witness arcs of length $\ge1/16$, forbidding all other such arcs.
Recurse per block and guessed quota. The sweep need not track length.

\paragraph{Representing quotas.}
Write $c_e^j=\langle\lambda_j,\rho_e\rangle$ modulo row and
column terms with rational vectors, promising
$|\rho_{\cdot,j}|(M)\le1$. Initially take red indicator $c_e$,
$\lambda_1=n_0$, $\rho_e=c_e/n_0$. Put
$\Lambda=\sum_j\Z\lambda_j$,
$D(\alpha)=\operatorname{dist}(\sum_j\alpha_j\lambda_j,\Lambda)$,
$K=1000(C+1)T$ and $B=4K$.

At rank zero check the constant quota totals and use ordinary
matching. If a shortest nonzero
$\lambda=\sum b_j\lambda_j$ has norm $\le4B\sqrt H$, put
$d_e=|\langle\lambda,\rho_e\rangle|$. The promises give
$d(x)\le4BH$, so a minimum-cost reference $P'$ has cost at most
$4BH$. Split with $\ell_{ij}=d_{ij}+d_{P'_i}$ and $L=24BH$.
Closed walks shorter than one have zero integer gain for $b\cdot c$.
Before reservations compare a short root path to $i$ followed
by $ij$ with one to $j$, closing by the same short return
as in~\cite[Claim~9.D, (9.4)]{bk}. Thus $b\cdot c$ gains are
potential differences and projecting off $\lambda$ changes
only row and column terms.

Otherwise at the matching $P$ constructed below test each grid
character $\alpha$ (take $0\le\alpha_j<1$) with $D(\alpha)\ge2K$.
Minimize $\ell(x)$ over
$\ell\ge0$ with $\ell(C')\ge\ang{\alpha\cdot g(C')}$ on directed
cycles. Compare the lengths for an entire fractional slice
in~\cite[Sec.~2.3]{ryuPack}. Splitting covers closed walks.
Shortest path potentials tracking one phase modulo $Q$ from each
start (cf.~\cite[Claim~8.A]{bk}) give a polynomial program with
dual flows yielding packings. Opposite orientations with opposite
signs and shared capacity give $V_\chi(x)$.

For minimum $\le T$ split with $L=3T$. In each block apply
Lemma~\ref{phase-height} to $a_{ij}=\alpha\cdot(c_{ij}-c_{P_i})$
and append the integer $j_e$ as quota label. Write $r'_e$ for
the signed error in \eqref{portal-protection-eq:potential}.
The heights telescope except at endpoints of $\le4F+16L$ paths
from neighboring cuts and reserved arcs. Hence
$|r'|(M)\le10L+4F+16L\le K$ on the witnesses being covered.
Append $r'_e/K$ to $\rho_e$, zero to old generators and
generator $(\sum\alpha_j\lambda_j,-K)$.

\paragraph{Depth and encoding.}
At rank $d$ track $\det\Lambda/(2K)^d$ using covolume in the
span. Each extension halves this ratio. Just before extending,
every rank-$r$ sublattice has determinant $\ge(4B)^r$ by packing
balls of radius $2B\sqrt H$ containing cubes of side $4B$.
After extension the bound is still $(2K)^r$. Indeed, for last
coordinate image $jK\Z$ with $j>0$ the kernel lies in the old
lattice, giving $\ge jK(4B)^{r-1}$. For $j=r=1$ the horizontal
component has norm $\ge2K$ by $D(\alpha)\ge2K$.

A run of $r$ projections after an extension divides the determinant
by the covolume of the lattice generated by lifts of the removed
directions, since successive shortest vectors are primitive and
their lengths are the orthogonal lengths of the lifts. Thus the
run cannot increase the ratio. Immediately after each extension
the ratio is at least one, so there are at most
$\max(0,\log_2(n_0/(2K)))$ extensions. A short initial direction
projects directly to rank zero. This proves inductively $p\le H$
and at most $H$ projections.

The triangular matrix before projections has absolute determinant
$n_0K^{p-1}$, denominator dividing $Q^p$ and summed column norms
$\le2n_0^2$ (each extension at most doubles and adds $K$).
Removed directions lift to a kernel lattice basis with successive
orthogonal lengths $\le4B\sqrt H$. Backward reduction thus lifts
short vectors to length $\le8BH$, including translates tested up
to $3K$. Cofactors bound coefficients by $N^{O(H)}$ for $n_0>B$,
so enumerate using rational Gram matrices. Otherwise only the
initial projection occurs. Accounting for known crossings, promised
block and prefix totals differ from potential sums by
$\le\sqrt p\|\lambda_j\|_2$ per quota, giving quasipolynomial
tables. Bounded potentials multiply label sizes at most polynomially per
extension. Basic covers have polynomial bit length independently
of $x$, and path potentials retain the cost denominator.

\subsection{Controlling prices and small cuts}
Project $\rho_e$ onto $E_0=\operatorname{span}\Lambda$ to get
$R_e=\pi\rho_e$. On $\mathcal L=\{\chi:D(\chi)<3K\}$ subtract a
closest lattice vector for $\xi_\chi$. This lift also represents
$\chi(k-g(P))$ on $R(x-P)$ by integrality. Variation is bounded
using $\sum x_e\|\rho_e\|_1\le p$.

\paragraph{Simultaneous lifts.}\label{red:tree}
For $V_\chi(x)\le m$, $m\ge1$, let $\ell$ be an optimal
undirected cover. Give both orientations capacity $x_e$, length
$\ell_e$ and opposite phases. Apply Lemma~\ref{angular-transfer-diamcut}
at radius $1/16$. Edges between components cost $O(m\log^2(2N))$
in $x$ since at least one orientation was deleted. Inside each
component apply Lemma~\ref{phase-height} to both orientations.
Their angles agree, so the height differences cancel on averaging.
Round potentials to the nearest multiple of $1/Q$. The centered
residues $r_e$ now have denominator dividing $Q$ and internal
magnitude $\le10\ell_e+1/Q$. Thus $|r|(x)\le2Am$ for
$A=O(\log^2(2N))$.

At each dyadic $m$ from one through $2^{\lceil\log_2N\rceil}$,
whenever such a character lies outside the current signed span,
append its lift and try the promise $|r|(M)\le4Am$. Failure
separates. Distinct subset sums bound each list by $h$. Keep lists
until lattice changes. Then $\omega_e=\|\rho_e\|_1+\sum_{m,r}|r_e|/m$
costs $\le C_0=p+4Ah(1+\lceil\log_2 N\rceil)$ on $x,M$.
Signed addition at the least scale $\ge v_\chi$ gives the lift.

\paragraph{Product flows.}\label{red:product}
We use the same cut test here and in Section~\ref{sup:lists}.
Let $X$ be balanced capacities on at most $2n$ vertices and
$\nu$ a probability with nonzero atoms $\ge1/(4n)$. In polynomial
time either route $\nu\otimes\nu$ under $O(\log^2(2n))X/r$ or
find $S$ with $0<\nu(S)\le1/2$ and $X(\partial S)\le2r\nu(S)$.

Indeed, if directed distance for lengths $l$ exceeds $a$ on mass
$\delta\le1/2$ or more of $\nu\otimes\nu$, some $f$ with
$f(v)-f(u)\le l_{uv}$ has mass $\ge\delta/4$ at both extremes
$0,a/m$, $m=1+\lceil\log_2(2n)\rceil$. Start with centers whose
closed out-balls of radius $a$ have mass $\le1-\delta/2$.
They have total mass $\ge\delta/2$. Grow their balls by steps
$a/m$. If the new union has mass $\le1-\delta/4$, take distance
from the previous union capped at $a/m$. Otherwise retain the
better half of the centers by covered mass. A singleton forces a stop.

Failed routing gives a zero cut or dual lengths $X(l)=1$ of
mean distance $D'>C\log^2(2n)/r$. Integrating the tail gives
$a\Pr[d>a]\ge D'/(2+2\log(16n^2))$ for some $a$ since each
positive pair has mass $\ge1/(16n^2)$. Apply the preceding argument
with the tail capped at half. Incoming capacity of upper level
sets integrates to at most one. Balance gives the required cut
for large $C$.

\paragraph{Peeling.}
Choose $U$ a sufficiently large polynomial in uniform bounds for
$H,C_0,K,T,a,\log(2N)$ and $1/\epsilon,1/\gamma$, at least
$10^8$ times their sum. Put $z=\omega/C_0$, $\eta=U^{-410}$,
$A=U^{120}$. Start the $z(M)$ budget at one, resetting on price changes.
Guess and fix the $\le1/\eta$ witness edges with $z_e>\eta$,
forbidding the rest above threshold. Enumerate for $n\le U^{500}$.
Enforce
\begin{equation}\label{red:peel}
|S|\le n,\quad x(\partial S)\le A
\quad\Longrightarrow\quad |S|/(2n)+z(x;S)<\eta .
\end{equation}

Give vertices masses $\nu_i=1/(2n)+\sum_{e\ni i}z_ex_e/2$.
Until peeled mass reaches $b=\eta/4$, a violation leaves mass
$\ge b$ on each side. Apply the product test on the remainder
with normalized masses, both orientations of $x$ and
$r=C A\log^2(2n)/b$ for large $C$. Routing would send at least
$b/4$ across the violating cut in one direction, beyond capacity.
Thus routing certifies \eqref{red:peel}. Otherwise peel the smaller
side. At termination both masses are $\ge b$ and summing the
cuts gives boundary $\le L_*=O(A\log^2(2n)/\eta)$.

On the smaller cardinality side $S$, if $|S|\ge\eta n/4$ try
$\le2L_*$ crossings, reducing order by factor $\le1-\eta/8$.
Failure separates by crossing number. Otherwise $z(x;S)\ge\eta/8$.
Try $\le32L_*/\eta$ crossings, reducing the larger child's budget
by $\eta/16$. On failure the two crossing ranges imply the separator
$z(M;S)\le\eta/16+\eta M(\partial S)/(32L_*)$. Also $\|\rho_e\|_1\le
C_0\eta<1$ now gives
$|c^j(M)-k_j|\le2n_0^2(n+p)<Q$ for every matching.

\subsection{Short connections and local search}\label{red:search}
We adapt Ryuzaki's exchange search, directed cuts and checkpoints
\cite[Lemmas~3--4, Sec.~5.1]{ryuPTAS}. For the bounded-cycle
search see also El Maalouly~\cite[Prop.~11]{elmaalouly}.
Assume $U\ge10^6\log_2(2N)$,
$z_e\le\eta=U^{-410}$, $z(x)\le1$. Give bipartite vertices
probability masses $\nu_i\le U^{-100}$, here uniform. We allow
returning a cut of $x$-capacity $\le U^{90}$ with both masses
$\ge1/64$, excluded here by \eqref{red:peel}.

Call $y\in[0,1]^{2n}$ admissible if $\nu(y)\le1/4$, row and column
sums differ by $\le D_0=U^{70}$ and $\pm(y_i-y_j)\le\kappa z_{ij}$
for one common sign, $\kappa=U^{62}$. Every fractional matching $Y$
then has $\operatorname{var}_y(Y)=\sum Y_{ij}|y_i-y_j|\le D_0+2\kappa z(Y)$
by summing signs. For each sign and list of $\le2U^{104}$ vertices
find by linear programming one admissible $y$ with values $\ge7/8$
there if possible. Include zero. This family $\mathcal Y$ has
$\log|\mathcal Y|\le U^{110}$. Put $S_y=\{i:y_i\ge3/4\}$.

\paragraph{Connecting positions.}
Suppose $z(P)\le U^4$, $z(P;S_y)\le U^{-18}$ for all tests.
Charge removals at heads. Set $l_{ij}=z_{ij}+z_{P_j}$,
$m_{ij}=l_{ij}+u_j$ for arbitrary $u\ge0$ of sum $\le U^2$,
$s=U^{-60}$ and $\Delta=U^{-10}$. At radius $s/8$ using $m$,
Lemma~\ref{angular-transfer-diamcut} deletes capacity $<U^{89}$
since $m(x)\le2U^4$. Topological prefixes have $x$-boundary
$\le2U^{89}$ by balance. Combining paired masses, the prefix
first reaching $1/64$ gives the alternative cut or a component
of mass $>1-1/32$.

For original distances $d_i$ to this component use row values
$\min(1,4d_i/s)$, increasing paired column values by
$4(z_{P_i}+u_i)/s$ clipped at one. For distances from it decrease
instead, clipping at zero. Both functions are admissible by distance
inequalities, row support outside the component and total adjustment
$\le8U^4/s$. In each orientation omit positions above a distance
threshold in $[s/4,s/2]$ of $x$-boundary $\le8m(x)/s$,
by integration and balance. Omitted rows score $\ge7/8$ on one
function. Retained pairs connect through the component at $m$-length
$\le2s$.

On a simple path or cycle of added cost $\le\sqrt U$, omitted
rows pay $\le U^{-16}$ in $P$. For each function list rows scoring
$\ge7/8$ in path order with weights $z_{P_i}$. Mark the first,
then whenever weight since the last mark exceeds $U^{-100}$,
resetting there. Choose $y\in\mathcal Y$ high on the $\le1+U^{104}$
marks. Its variation along this alternating path is $\le U^{71}$
since one sign on additions costs $\le\kappa\sqrt U$ and signed
sums on additions and removals agree up to one. Each gap or tail
missing a listed row from $S_y$ spends $\ge1/8$ variation and has
unmarked weight $\le U^{-100}$. Thus cost is $\le U^{-18}+8U^{-29}$
per function. The same argument bounds added costs on cycles of
matchings meeting these test bounds and costing $\le\sqrt U$.

Call portions between successive retained positions excursions,
counting wholly omitted cycles as single excursions. On cycles
of length $>\Delta/4$ with excursions of length $\le\Delta/100$,
group until first reaching $\Delta/8$, keeping the tail. Close
the $\le12l(C)/\Delta$ groups via a fixed retained root, paying
$m$-length $\le4s$ each.

\begin{lemma}\label{red:descent}
Suppose $\|a_e\|\le z_e,\ \|t\|\le1$ and initially
$z(P_0)\le1,\ z(P_0;S_y)\le U^{-26}$ for all tests.
Whenever $r=a(P)-t$ has norm $>1/U$, suppose some matching $M$ has
$z(M)\le\sqrt U$, $-2\langle r,a(M)-t\rangle\ge-U^{-4}$ and
$z(M;S_y)\le U^{-400}$ on every test.
Without knowing $M$ we can deterministically reach $\|r\|\le1/U$
or find the alternative cut in time $N^{U^{O(1)}}$, maintaining
$z(P;S_y)\le U^{-18}$ throughout.
\end{lemma}
\begin{proof}
Decrease $F=\|r\|^2+U^{-3}z(P)\le5$, so $z(P)\le U^4$.
For $\mu=U^{20}$ and test weights $b_y$ initially one score $e=ij$ by
\[
-2\langle r,a_e-a_{P_j}\rangle-U^{-3}(z_e-z_{P_j})
-4\Delta l_e-w'_e,\qquad
w'_e=\mu z_e\frac{\sum_{y:e\text{ meets }S_y}b_y}{\sum_y b_y}.
\]
Charge designated returns another $\mu l_e$. Seek a simple cycle
$C$ of length $\le\Delta$, score $\ge\tau=U^{-500}/n^2$ and
nonreturn additions costing $\le U^{-200}$ per test. Flipping
decreases $F$ by $\ge\tau+3\Delta l(C)+w'(C)+\mu l(C_{\rm ret})$
since the quadratic remainder is $\le l(C)^2$.

For $l(C)\le\theta=U^{-140}$ multiply $b_y$ by
$1+z(C;S_y)/\theta$ on additions. Their sum grows by factor
$1+w'(C)/(\mu\theta)$. Since $\log(1+t)\ge t/2$ on $[0,1]$
these additions cost $\le2\theta\log|\mathcal Y|+10/\mu$ per test.
Longer steps number $\le5/(3\Delta\theta)$ and returns cost
$\le5/\mu$ altogether, proving the invariant.

Before returns $M$ scores $\ge2\|r\|^2-U^{-4}-U^{-5/2}
-8\Delta U^4-\mu U^{-400}\ge U^{-2}/2$. Connect as above with
$u=0$. The marked row bounds and $z_e\le\eta$ give excursions
shorter than $\Delta/100$. Keep short cycles and close groups on
the rest. The $\le24U^4/\Delta$ returns lose $\le(9+2\mu)4s$
each. Some walk scores $\ge U^{-2}/(6n)$.

Guess its endpoints and return (possibly empty). Cut the original
part whenever length reaches $\beta=U^{-350}$, keeping the tail.
Guess the $\le1+\Delta/\beta$ pieces by endpoints and lengths
rounded up edgewise on mesh $U^{-400}/n^2$, requiring lengths
$\le3\beta$ summing to $\le\Delta/3$. Send unit flow per piece
tracking position, rounded length and arc count up to $n$. Require
expected score including return $\ge U^{-2}/(6n)$ and expected
nonreturn costs $\le U^{-400}$ per test. Original pieces certify
feasibility.

Draw pieces independently from flow decompositions. For test costs
$X_{iy}\le3\beta$ set $L_y=2^{-\lfloor U^{-200}/(3\beta)\rfloor}
\prod_i(1+X_{iy}/(3\beta))$. This reaches one on violation by
$1+t\ge2^t$ on $[0,1]$, with expectation at most the prefactor
times $\exp(U^{-400}/(3\beta))$. Maximize score minus
$2U^{25}\sum_y L_y$ by conditional expectations. Initial expectation
exceeds $U^{-2}/(10n)$ since $\log n\le U$. Absolute score is
$\le U^{25}$ so all tests pass. Splitting yields $\le n(3+\Delta/\beta)$
simple cycles, some meeting the threshold. The $\le5/\tau$ steps,
guesses and rational programs fit the stated time.
\end{proof}

\paragraph{Starting the search.}
For each $y$ try upper level cuts in $(1/2,3/4)$ of upper size
$\le n/2$, guessing $\le U^{90}$ crossings and reducing the larger
child's budget by $U^{-400}$. Integration gives a level with
$\le8(D_0+2\kappa)$ crossings in $M,x$ together, hence the size
bound by \eqref{red:peel} and $\nu(y)\le1/4$. Failure ensures
$z(M;S_y)\le U^{-400}$ on promised witnesses.

Take minimum-$z$ matching $P_0$ costing $\le1$. Dual potentials
$\phi_i-\phi_j\le z_{ij}$ tight there have $\operatorname{var}_\phi(x)\le2$
by nonnegative signed sum. Clip around their median at distance
$r_*=U^{-100}$. Each outer tail lies beyond a level of $x$-boundary
$\le2/r_*$ by integration, costing $x$ at most $\eta$ by \eqref{red:peel}.
Residual differences are nonnegative on $P_0$ and sum to $\le2\eta$
by evaluation on $x$. For each test use the preceding level argument
with $P_0$ replacing $M$. Summing centered clipped potentials on
upper rows minus upper columns bounds internal clipped cost by
$\eta$ plus $r_*$ per crossing of $x$ or $P_0$. Adding $\le2r_*$
per crossing gives $z(P_0;S_y)\le U^{-26}$.

Use $a_e=(R_e/(2C_0),z_e/2)$, $t=(R(x)/(2C_0),t_*)$, trying
$t_*\in[0,1/2]$ on mesh $U^{-12}$. Quotas force $R(M)=R(x)$
as generators span $E_0$, so one trial meets Lemma~\ref{red:descent}
if a witness exists. Discard failures. Success gives
$z(P)\le2,\ \|R(P-x)\|\le2C_0/U\le1/(1000K)$.

\subsection{A common supply of short exchanges}
Passing the directed tests at $P$ gives packings under $x$ of
variation $>T$ for each $\chi\notin\mathcal L$. For unit $v\in E_0$
set $f_{ij}=\langle v,R_{ij}-R_{P_j}\rangle/C_0$, so $|f|\le l$.
Write $3Kv=\sum\alpha_j\lambda_j$, at distance $3K$ by the shortest
vector bound. Rounding to the grid changes distance by $\le2n_0^2/Q$
and variation under $x$ by $\le2n_0^2(p+2C_0)/Q<T/4$ using $\rho$
on both halves. Thus some packing has absolute $f$-gain sum
$>T/(4KC_0)$. Keep positive cycles or subtract negative cycles
from $x$ and decompose the remaining circulation. Since $f(x)\ge-2/U$,
one choice gains $>T/(10KC_0)$.

For angle or $f$ maximize reward over row packings on cycles of
length $\le\Delta$ with total length $\le10$. We claim values
$\ge T/3$ and $\ge\delta/C_0$ respectively. Otherwise dual prices
$p_{ij}=u_j+\lambda l_{ij}$, $u,\lambda\ge0$, with $\sum u_j+10\lambda$
below the claimed value cover short cycles and hence short closed
walks. Connect with these $u$. Omitted pairs $S$ have
$x(\partial S)\le U^{120}$ and size $\le n$, so $z(x;S)\le\eta$.
Excursions longer than $\Delta/100$ pay $>\Delta/200$ on additions
touching $S$ by the marked row bound for added cost $\le1$ and
endpoint cost $\le\eta$. Their total weight is $\le200\eta/\Delta$
and weighted length $\le\eta+(200\eta/\Delta)z(P)$ by simplicity.
Discard affected cycles for angles, just those excursions for $f$,
losing $\le10^3\eta/\Delta$.

Keep cycles of length $\le\Delta/4$ intact and close groups as
before, allowing one extra tail per discarded excursion. For $f$,
each group gains at most its price plus $8s(1+\lambda)$ by closing.
For angles subtract round trips between breakpoints and root along
the same paths from the closed gains. This recovers original gains,
giving the same bound by subadditivity. As $l(x)\le3$, total reward
is $\le p(x)+10^3\eta/\Delta+8s(1+\lambda)(36+200\eta)/\Delta$,
a contradiction.

From each start route flows tracking position, gain in $G$, arc
count up to $n$ and summed rounded lengths $\lceil nl_e/\Delta\rceil$
up to $2n$, terminating on return. This admits the required cycles
and linear constraints on arrivals, true length, real gains and
terminal angles. Splitting preserves real gains and only increases
variation. Each walk costs $\le2C_0\Delta\le\gamma/T$ in $\omega$.

\paragraph{Covering characters.}\label{red:greedy}
We use one greedy rule throughout. In $G$ or its dual a maximal
\emph{dissociated} subset (distinct subset sums) of any family
has size $<h$ and spans the family by signed sums. If each test
has a witness scoring $\ge a$, let that witness cover every test
scoring $\ge a/h$. For symmetric subadditive scores, successively
choosing uncovered tests stops before $h$ choices. Otherwise a
signed relation among the first $h$ would contradict subadditivity
on its earliest witness.

Apply this to $\chi\notin\mathcal L$ with angular value and
$a=T/3$. Half the uniform mixture of selected packings gives
value $\ge T/(6h^2)$ on all such tests (use zero if none).
By separation
real gains contain the radius-$\delta$ ball in original units.
Add weight $1/(4p)$ on packings achieving each $\pm\delta\pi e_j$.
Taking fractions by projected coordinates realizes the claimed ball.

All programs have quasipolynomial size. Lattice changes, list
additions and scalar resets occur polylogarithmically often per
branch. Other splits reduce budget by $\ge\eta/16$ or order by
factor $\le1-\eta/8$. This proves Proposition~\ref{red:main}.
\hfill$\square$

\section{Choosing gains before revealing exchanges}\label{ch:sec}
A packet law $\mu$ is \emph{lazy} if the empty packet has mass
$\ge1/2$. Its energy is $E_\mu(\chi)=\E_\mu\ang{\chi(g(P))}^2$.

\subsection{From fractional packings to packets}
\begin{lemma}\label{ch:packets}
At a fixed matching let each requested character have an exchange
packing $y$ of row loads $\le1$, angular value $\ge S\ge1$ and
price $\le W$ counting both halves, with data per request.
There is a lazy law of energy $\ge\alpha_0$ on all requests,
$1/\alpha_0=\poly(h,\log(2N))$. It mixes the empty packet with
at most $h$ laws, each from one request, of support price
$\le CW/S$, $C=\poly(\log(2N))$, and arc probabilities
$\le y_e^+/S$ for added loads $y_e^+$.

Given $K_0$ packings per request on distinct members of a common
disjoint family of row sets, its constituent law can average over
them with these bounds per packing and unchanged $\alpha_0$.
Each nonempty packet uses one member, each member with probability
$\le1/K_0$.
\end{lemma}
\begin{proof}
Preserve angular value and arc loads on $\le N+2$ cycles by linear
dependence. Make $\lfloor my_C\rfloor$ copies for $m=10(N+2)$,
losing $\le(N+2)/2$ in absolute angle. Choose the better sign and
take positive angles until their sum $s$ reaches $mS/3$, so $s\le mS/2$.
Assign these copies independently to $B=\lceil mS\rceil$ uniform
bins. For angular sums $x_b$ and row loads $d_{bv}$,
$\E\sum x_b^2\le s/2+s^2/B\le s$ and $\E2^{d_{bv}}\le(1+1/B)^m\le3$.
For $J=\lceil\log_2(100NB)\rceil$ achieve
$\sum_b x_b^2/(4s)+\sum_{b,v}2^{d_{bv}-J}<1$ by conditional expectations.

Stop each bin upon reaching $1/4$ or exhaustion. Distance modulo one
is $\ge u_b=\min(x_b,1/4)$ since steps are $\le1/2$. Bins above
eight carry $\le s/2$, so $\sum u_b\ge s/64$. Pad each retained
circulation with dummy loops to degree $J$. At each positive degree
the normalized adjacency matrix is doubly stochastic, so the
bipartite support has a perfect matching~\cite{birkhoff}. Remove
one at a time and drop dummies to get $J$ packets. Uniform choice among $BJ$
packets gives by subadditivity and Cauchy--Schwarz energy
$\ge\sum u_b^2/(BJ^2)\ge1/(10^6J^2)=\gamma$ and arc probabilities
$\le my_e^+/(BJ)\le y_e^+/S$. Departures determine removals, so
expected price is $\le W/S$. Replace packets above $2W/(\gamma S)$
by the empty packet, retaining energy $\ge\gamma/2$. Bound $\gamma$
uniformly using $S\le N$ and average disjoint copies now.

Apply the greedy rule of Section~\ref{red:greedy} to expected
angle with $a=\gamma/2$ (angles are at most one). Mix selected
laws uniformly with mass $1/2$, otherwise doing nothing.
Jensen gives energy $\ge\gamma^2/(32h^3)$. With no requests do nothing.

\end{proof}

\subsection{Conditioning on a sum}
A prescribed total can force a particular exchange. We discard such
totals and show that the remaining ones still approximate the target.
The bound on five draws will control rerouting in \unitref{layer-changes}.

Write $[L]\Omega$ for sums of at most $L$ signed members with
repetitions. Put $L_0=10^8h^4$, $e_0=1/(1000L_0)$ and
$L_1=\lceil10^8h^4/e_0^2\rceil$.

\begin{lemma}[Choice of list gains]\label{ch:choice}
For $0<\alpha\le1/4$ there is a common length $l=\poly(h,1/\alpha)$.
From each lazy $\mu$ alone fix a normalized restriction $\lambda$,
a center $a(\mu)$ summing at most $l$ supported gains, and good
totals. Conditioning $l$ independent $\lambda$ draws on a good
total gives pointwise domination by $64\mu^{\otimes j}$ on any
$j\le5$ positions.

Take one to three laws $\mu_i$ and $(L,\xi)=(L_0,1/40)$ or
$(L_1,e_0)$. Suppose each character of $[L]\Omega\setminus\mathcal E$
has energy $\ge\alpha$ in some law and $0\in\mathcal E$.
If $v\in G$ satisfies $\ang{\chi(v-\sum a(\mu_i))}\le1/10$
on $\mathcal E$, there are good totals $Y_i$ with
$\ang{\chi(v-\sum Y_i)}\le\xi$ on $\Omega$. Conditioned lists
can then be independent. Construction takes deterministic polynomial
time in $q,l$ and the explicit rational inputs.
\end{lemma}
\begin{proof}
Put $\epsilon=1/3000$, $\delta=\epsilon/(10^8h)$, $b=1000h$,
$\zeta=\delta/(2h)$ and $l=\lceil10^4bh/(\alpha\zeta^2)\rceil$.
While some character has second moment $\le b/l$ on the remaining
submeasure but distance $>\delta$ on a remaining gain, delete its
points at distance $\ge\zeta$. Each step costs $\le b/(l\zeta^2)$.
A witness for the last participating character precludes any signed
relation among $h$ steps. Thus loss is $<\alpha/4$. The normalized
remainder $\lambda$ is lazy. On $\mathcal D=\{\chi:E_\lambda(\chi)\le b/l\}$
all retained gains have representatives $|t_\chi(x)|\le\delta$.
This matrix has rank $<h$ since signed relations on $h$ rows lift
by $h\delta<1$. Between floors and ceilings of $l\lambda(x)$ take
a vertex preserving the weighted row sums and total $l$. Round down the $\le h$
fractional entries. The gain sum $a(\mu)$ satisfies
$\ang{\chi(a(\mu))-l\E_\lambda t_\chi}\le h\delta$ on $\mathcal D$.

\paragraph{Bad totals.}
Let $p=\lambda^{*l}$ and $f=\lambda^{*(l-5)}\le32p$ by laziness.
Call a supported total good if any $j\le5$ conditioned positions
are dominated by $2\lambda^{\otimes j}$. Since $\lambda\le2\mu$,
this suffices.
For every $K\ge0$ we claim
\begin{equation}\label{ch:tail}
\sum_{s\ {\rm bad}}K(s)p(s)
\le\epsilon\max_a\sum_s K(s)p(s-a).
\end{equation}

Write $\widehat f(\chi)=\sum_x f(x)e^{2\pi{\rm i}\chi(x)}$.
Using two independent draws with one zero and
$1-\cos(2\pi t)\ge8\ang t^2$ gives $|\widehat\lambda|^2\le1-8E_\lambda$.
Thus Fourier projection $f_0$ onto $\mathcal D$ has
$\|f-f_0\|_\infty\le e^{-2b}=\omega$.

For $T_x f(s)=f(s-x)$, $m=\lfloor1/(4\delta)\rfloor$ put
$D_x=({\rm i}/m)\arcsin((T_{mx}-T_{-mx})/(2{\rm i}))$.
The inverse sine series has nonnegative coefficients summing
to $\pi/2$, so kernel norm in $\ell^1$ is $\le\pi/(2m)$.
On $\mathcal D$ its multiplier is $2\pi{\rm i}t_\chi(x)$ since
$|2\pi mt_\chi(x)|\le\pi/2$. Take maximal dissociated $X$ among
retained gains. For any sum $y$ of at most five,
$T_y f_0=\exp(\sum_{x\in X}u_xD_x)f_0$, $|u_x|\le5$, by signed
spanning. For $A$ the sum of absolute kernels over $X$,
$M=\sum_{r\ge1}5^r A^{*r}/r!$ has
$\|M\|_1\le e^{500h\delta}-1\le\epsilon/500$.
Thus $|T_y f-f|\le M*|f_0|+2\omega\le M*f+3\omega$ uniformly.

For $j$ prescribed gains summing to $y$, conditional density
relative to independent packets is $T_y\lambda^{*(l-j)}/p$.
Both numerator and denominator average these translates.
Hence on bad totals $p\le2M*f+6\omega\le64M*p+6\omega$.
This proves \eqref{ch:tail} since the maximum is $\ge\sum K/q$.

\paragraph{Simultaneous choice.}
Take maximal dissociated $\Psi\subseteq\Omega$. For $m=\lfloor L/h\rfloor$
normalize the product $\prod_{\psi\in\Psi}\cos^{2m}(\pi\psi(z))$
to a probability $K(z)$. Its Fourier coefficients lie in $[0,1]$
with support in $[L]\Omega$. If a test in $\Omega$ exceeds $\xi$,
one in $\Psi$ exceeds $\xi/h$, so $K(z)\le e^{-4m\xi^2/h^2}<1/(100q)$.

Let $S$ sum independent totals of laws $p_i$. Supported frequencies
with $\sum_i E_{\lambda_i}\le b/l$ lie in all $\mathcal D$ and
in $\mathcal E$ by trimming. There
$e^{-2\pi{\rm i}\chi(v)}\prod_i\widehat\lambda_i(\chi)^l$
has argument within $\pi/3$ of zero. Indeed for centered
$U=t_\chi-\E t_\chi$, Taylor gives $\E e^{2\pi{\rm i}U}$
real part $\ge0.99$ and imaginary magnitude $\le84\delta\E U^2$.
Total error is $\le86b\delta+2\pi(3h\delta+1/10)<\pi/3$.
Sum $\widehat K(\chi)\prod_i|\widehat\lambda_i(\chi)|^l$
over these frequencies to obtain $B\ge1$. The rest contribute
$\le qe^{-4b}<1/100$. Inversion yields $q\E K(v-S)\ge B/2-1/100$
and $q\max_z\E K(z-S)\le B+1/100$. Apply \eqref{ch:tail} per list
averaging over the others. Bad outcomes cost $\le3\epsilon(B+1/100)/q$
and failed tests $\le1/(100q)$. Enumerate totals, checking phases
and convolution ratios on up to five gains with rational arithmetic.
Convolutions use powers up to $l$ of a common denominator.
\end{proof}

\proofunit{zonotope-bands}{A covering lemma on the torus}
For integer $h\ge2$ set $\delta=1/100$, $M=10^{10}h^5$, $L=hM$,
$T=100h^2$, $A=h^2T$. For compact convex $Z\subseteq\R^d$
symmetric about zero write $s_Z(w)=\max_{z\in Z}w^\top z$.
\begin{lemma}\label{zonotope-bands-lem:cover}
Let $d\le h,\ b\in\R^d$. If each $w\in\Z^d$ of $\|w\|_1\le L$
satisfies $s_Z(w)\ge A$ or $\dd{w^\top b}\le1/8$, some $z\in Z$
satisfies $\dd{z_i-b_i}\le\delta/h$ for every $i$.
\end{lemma}
\begin{proof}
Choose a basis $z_1,\ldots,z_r$ from $Z$ maximizing absolute
determinant on its span. Column replacement gives
$s_Z(w)\le r\max_j|w^\top z_j|$. For independent uniform
$U_{ja},U'_{ja}$ on $[0,1]$ let
$X=\sum_{j=1}^r\sum_{a=1}^T (U_{ja}-U'_{ja})z_j/(rT)\in Z$,
zero for $r=0$. Its Fourier transform is the product of
$(\sin(\pi t)/(\pi t))^{2T}$ over $t=w^\top z_j/(rT)$, one at
zero. It is nonnegative and $\le\pi^{-2T}$ when $s_Z(w)\ge A$.

The kernel $K(x)=\prod_i\cos^{2M}(\pi x_i)$ has nonnegative
Fourier coefficients summing to one, supported on $\|w\|_1\le L$.
Its constant term is $\ge(2M+1)^{-d}$ by central binomial coefficients.
Narrow directions contribute nonnegative real parts, so
$\E K(X-b)\ge(2M+1)^{-d}-\pi^{-2T}>\exp(-4M\delta^2/h^2)$
using $\log(2M+1)\le40h$. Outside the box $K$ is at most this last bound.
\end{proof}

\section{Rounding short exchanges}\label{sec:round}
\proofunit{fractional-tiny-rounding}{Rounding a fractional packing}
On a digraph with rational labels and lengths $\|c_e\|\le z_e$,
put $y=\sum y_C\ind_C$ for listed simple cycles (loops allowed)
of rational weights $y_C\ge0$. Let $N\ge2$ bound input size,
vertices, arcs and list length.
For $0<\epsilon\le1$ put
$L=10^6(\lceil\log_2(2N)\rceil+\lceil1/\epsilon\rceil)$,
$D=L^4$, $\eta=L^{-8}$, $H=L^{12}$, $\beta=H^{-1200}$.

\begin{lemma}\label{fractional-tiny-rounding-th:round}
If $y$ has vertex loads $\le1$, $z(y)\le1$ and supported cycles
cost $\le\beta$, we can find vertex-disjoint cycles $P$ with
$\norm{c(P)-c(y)}\le\epsilon$ deterministically in time
$N^{L^{O(1)}}$ with absolute exponent.
\end{lemma}
\begin{proof}
Scale weights by $1-1/L$, losing $\le1/L$. Complete used arcs
to fractional assignment $x$ with dummy loops of zero length
and label, each of weight $\ge1/L$. Removing dummies gives packings.

For pieces costing $W=z(y)>\eta$ give bipartite vertices masses
$\lambda_i=\sum_{e\ni i}x_ez_e\le\beta$. Use Lemma~\ref{red:descent}
with $U=H$, $\nu_i=\lambda_i/(2W)$, $a=c$, $t=c(y)$ and dummy
initial matching. Split on proposed cuts of capacity $\le H^{450}$
with both masses $\ge\sigma=H^{-450}$ in $\lambda$, including
the alternative cut. Also try each test's upper levels in $(1/3,1/2)$.
Upper mass is $\le3W/2$ and some level has capacity $\le6(D_0+2\kappa)$
by integration, so absent a split $z(x;S_u)\le\sigma$.

Discard cycles crossing a split or using separated positions,
of weight $\le2LH^{450}$ by the dummy bound. Recurse on intact
positions per side, updating $x$. Children cost
$\ge\sigma/2-2LH^{450}\beta\ge\sigma/3$. Thus $\le3/\sigma$ splits
lose $\le6LH^{450}\beta/\sigma$.

Before searching each large piece, and jointly for small pieces
$W\le\eta$, independently round $Dy_C$ to neighboring integers
$J_C$ preserving expectation. Put $Z=\sum J_C\ind_C$. Since
$\E(1+s)^{J_C}\le e^{sDy_C}$ for $s\ge0$, load penalties
$(1+1/L)^{\sum_{C\ni v}J_C-D}$ have expectation $\le e^{-L^2/2}$
by slack. For $0\le b_C\le\beta$ the penalty
$2^{-m}\prod_C(1+b_C/\beta)^{J_C}$ reaches one at
$\sum J_C b_C\ge m\beta$ by $1+s\ge2^s$ on $[0,1]$.
Use total cost threshold $4D$, plus $4D\eta$ per small piece
or $H^{-400}$ for cost at each large piece test. Since
$D\sigma\ll H^{-400}$, test penalties have expectations
$\le e^{-H^{800}/2}$ even with $\exp(H^{110})$ tests.

Minimize penalties plus $\norm{c(Z)/D-c(y)}^2$ by conditional
expectations. Independence bounds expected square by
$\sum y_Cz(C)^2/D\le\beta/D$, giving sum $<H^{-20}$.
Pad with dummy loops and factor $Z$ into $D$ matchings.
On large pieces each costs $\le4D\le\sqrt H$ and meets all tests.
Mean label error $\le H^{-10}$ and $\|r\|\le\sqrt5$ give some
factor satisfying the linear inequality in Lemma~\ref{red:descent}
per step. Thus we obtain a split or error $\le1/H$.

Factor small pieces separately and choose independent uniform factors.
Each costs $\le4D\eta$, total expected cost $\le4$, so summed
label variance is $\le16D\eta$. Use conditional expectations.
Combined error is at most
$1/L+6LH^{450}\beta/\sigma+1/(\eta H)+H^{-10}+4\sqrt{D\eta}<\epsilon$.
Polynomial penalty exponents in $L$ give the stated bit bound.
\end{proof}

\proofunit{fractional-marginals}{Preserving arc bounds}
On a bounded price polytope suppose an oracle returns affine
charges below $b$ of uniformly bounded bit length. Run ellipsoid
feasibility requiring every charge $\ge b$. With a common facet
bound the same run certifies infeasibility for the recorded
replies alone~\cite[Thm.~6.4.1, proof of Lemma~6.5.15]{gls}.
Minimax mixes these polynomially many replies by linear programming
to charge $\le b$ everywhere in expectation.
\begin{lemma}\label{fractional-marginals-th:upper}
Write $x$ for the preceding fractional loads. For sufficiently
small $\beta$ of reciprocal polynomial in $\log(2N),1/\epsilon$,
we can find in time $N^{\poly(\log(2N),1/\epsilon)}$ a law of
polynomial support on packets $P$ satisfying
$\norm{c(P)-c(x)}\le\epsilon,\ z(P)\le z(x)+\epsilon$ and
$\Pr[e\in P]\le x_e$.
\end{lemma}
\begin{proof}
For prices $a\ge0$ on the support with $a(x)=1$, discard cycles
of $a$-price $>\gamma$, losing $\le\beta/\gamma\le\epsilon/10$
in norm. Round labels $(c_e,z_e,a_e)/3$ with lengths
$(2z_e+a_e)/3$ to accuracy $\epsilon/10$. Total length is $\le1$
and cycle length $\le\gamma$ for suitable inverse polynomial
$\gamma\ge\beta$. This gives both sure bounds and $a(P)<1+\epsilon$.
Minimax and single-arc prices give marginals $\le(1+\epsilon)x$.
Apply at accuracy $\epsilon/3$ to $x/(1+\epsilon/3)$.
The zero packing needs no rounding.
\end{proof}

\section{Inserting and combining exchanges}\label{sec:insertion}
To resolve overlaps we round fractional switches for short cycles
and reconnect paths for long ones. Load means probability of use
or total packing weight. All laws are finite.

\proofunit{tiny-insertion}{Short switches}\label{unit:shadow-cells}
Complete a packet $P$ of disjoint cycles by free dummy loops.
An alternating cycle switches matched pairs, charging both added
and removed lengths. Write $D(a)$ for the signed physical change
of a fractional switch packing $a$.

\begin{lemma}\label{tiny-insertion-th:main}
At load bound $\kappa$ and individual cost bound $\beta/2$
in lengths $z$, either $\sum z_e|D(a)_e-Y_e|\le\epsilon$
is feasible, or some $|b_e|\le z_e$ and pair tolls $l_v\ge0$ satisfy
\[
\kappa\sum l_v<-b(Y)-\epsilon,\qquad
b(D(C))+\sum_{v\in C}l_v\ge0
\]
for every allowed switch $C$. A feasible packing can be found
in polynomial time allowing individual cost $\beta$.
\end{lemma}
\begin{proof}
Use minimax on $\max_b b(D(a)-Y)$ and dualize the minimum
over packings. For the edge $E_v$ matching column $v$ to row
$m(v)$ a residual step $e=uv$ leads to $m(v)$ at cost
$w_e=z_e+z(E_v)$. For each start, layer closed walks by steps
and rounded units $\lfloor 2nw_e/\beta\rfloor$, both bounded
by the order $n$. Impose loads and errors on flows counting
multiplicities. Decompose flows and split walks into cycles,
omitting matched loops. This covers all required cycles and
outputs only cycles of cost $\le\beta$.
\end{proof}

We use one observation twice. Suppose $|c|\le L$ and $c(C)\ge0$
on cycles of $L$-length $\le b$. After Lemma~\ref{angular-transfer-diamcut}
at radius $r=\xi b/50$, $0<\xi<1$, lengths $c+\xi L$ admit
shortest path potentials. Indeed split longer cycles on reaching
length $b/4$, into $\le5L(C)/b$ pieces of length $\le b/4+r$.
Close each at length $\le r$. The resulting short walks have
nonnegative cost by splitting, so each piece costs $\ge-r$.

\begin{lemma}\label{adaptive-price-insert}
Let $P$ be random with $z(P)\le H$, vertex loads $\le A\kappa$,
and $o=\E P$. Fix a fractional cycle packing $y$ of $z$-cost
$\le1$, individual cost $\le\gamma$ and vertex loads $\le\theta$.
Allow lengths $z_P\ge z$ chosen from the old outcome with
$z_P(P),z_P(o)\le H+1$ and $(z_P-z)(y)\le\epsilon/100$.
Except on probability $\eta$, every subpacking $y'\le y$ in
cycle coordinates with arc totals $Y$ admits switches at $P$
of load $\le\kappa$, individual $z_P$-cost $\le\beta$ and
$\sum z_P(e)|D(a)_e-Y_e|\le\epsilon$.
It suffices that $\kappa,\gamma,\theta/\kappa$ be small inverse
polynomials in $H,A,\log(2N),1/\epsilon,1/\beta,1/\eta$,
where $N$ bounds graph size, $H,A\ge1$ and
$0<\epsilon,\eta,\beta\le1/2$.
\end{lemma}
\begin{proof}
If $N\kappa\le\epsilon$ take no switches, since
$z_P(y)\le N\theta\gamma+\epsilon/100$.
Otherwise $\log(1/\kappa)$ is polynomial. Suppose failure at
$\beta/2$ on mass $>\eta$. In each failing outcome (row)
fix a certificate from Lemma~\ref{tiny-insertion-th:main}
with lengths $z_P$. Apply the observation at threshold
$\beta/2$ with $L_e=w_e+l_{m(v)}$, $c_e=b_e-b(E_v)+l_{m(v)}$,
$\xi=\epsilon/40$ and $b$ zero on dummies. Capacities
$\ind_{\rm dummy}+(y_e+o_e)/\kappa$ sum to $\le A+2$ per
column, of total $L$-cost
$\le(H+3)/\kappa+(A+2)(H+1+2/\kappa)$.
Thus for polynomial $J_0$ and $J=J_0/\kappa$ the deleted
dummies $F_d$ and physical arcs $F_p$ satisfy
$|F_d|\le J$, $(y+o)(F_p)\le\kappa J$.

For shortest path potentials $r$ put $p_v^-=r_{m(v)}+b(E_v)$,
$p_v^+=r_v$ at entrance and exit and
$a_v=(1+\xi)l_{m(v)}+\xi z_P(E_v)$.
Enlarge $J_0$ so $H+1+\sum a_v\le J$. Then
\[
p_v^- -p_u^+\le b_e+\xi z_P(e)+a_v\ (uv\notin F_p),
\qquad p_v^- -p_v^+\le a_v\ (v\notin F_d).
\]
On own arcs $p_v^- -p_u^+=b_e$ even on exceptions.
Unused vertices have equal heights. Cut $P$ between entrance
and exit at $F_d$. Its downward variation is at most $J$.

\paragraph{Marking jumps.}
On supplied cycles avoiding both exceptions, upward jumps
at vertices total at least
$t_C=\min\{z(C),(-b(C)-\xi z_P(C)-\sum_{v\in C}a_v)_+\}$.
Thus $\sum y'_Ct_C\ge\epsilon/2$ there. Starting from
$-b(Y)>\epsilon$, tolls, exclusions and clipping cost at most
$2\xi+\theta J+\gamma(\kappa+\theta)J+2(z_P-z)(y)$.
A column draws $C$ with probability $y_Cz(C)$ (possibly null)
and a uniform seed. In each failing row mark portions of upward
jumps of total length $t_C$ by sampling a point there at density
$y'_C/(y_Cz(C))$, leaving remaining probability unmarked.
Under the column law level density at each vertex is $\le\theta$.
Columns marked with row probability $\ge\alpha=\eta\epsilon/4$
retain mass $\ge\alpha$.

\paragraph{Separating cells.}
Order cells keeping surviving column cycles internal. Cutting
a packet at $G$ steps to higher cells leaves $\le G$ paths
visiting cells in decreasing order, hence $\le G$ fragments
per cell besides cycles.
Take $t=\lceil20\alpha^{-1}\log(100J/\alpha)\rceil$,
$G=10^4t(2+H+J_0+AJ_0)/\alpha$, $C_0=tG$, $\sigma=C_0/J\le1$.
From one cell make $t$ rounds splitting cells of remaining
mass $>\sigma$. Cell count stays $\le1+t/\sigma\le2J/G$.
Maintain expected ascents $\le\alpha G/4$ on an independent row.

Sample a row, skipping nonfailures and rows above $G$ ascents.
Restrict to cells and cut at $F_d$, giving $\le3J$ fragments.
In each active cell with marks take their median level $r$.
Split by exit height at a uniform threshold in $[r-1,r+1]$,
higher child above lower. Discard columns meeting exceptions,
marked in that interval, or straddling the threshold. Clipped
to these intervals, upward jumps at uncut vertices sum to
$\le7J$ by telescoping. Thus expected losses are respectively
$\le\gamma(\kappa+\theta)J,\ 7\theta J,\ \gamma(4+8\theta J)/2$.
Indeed upward crossing probability per step is at most half the
clipped increase and $z_P(y)\le2$. Likewise new ascents on
an independent row average $\le\kappa J+A\kappa J+(2H+2+8A\kappa J)/2$
by charging exceptions and exit-to-exit increases.
Fix thresholds within three times both bounds. Summing verifies
the ascent bound and loses $\le\alpha/10$ mass.

For cell mass $m$ and mark mass $I$, children have mass
$\le m-I/2$ by the median. Counting skips as zero,
$\E I\ge3\alpha m/4$. Since child squares sum to
$\le m(m-I/2)$, choose the row shrinking total active squares
by factor $\le1-\alpha/4$. Discard remaining active cells at
cost $\le(1-\alpha/4)^t/\sigma$ and cells below $\alpha/(100J)$
at cost $\le\alpha/50$. Mass $\ge\alpha/2$ remains with cell
masses $\alpha/(100J)\le M_a\le C_0/J$.

\paragraph{Three incompatible orders.}
Suppress marks above $G$ ascents per row or $R=100C_0/\alpha^2$
own dummy cuts per cell, losing $\le\alpha/4$ probability per
column and $\le\alpha^2/100$ mass per row respectively. With
$\le L=G+R$ open pieces per remaining cell retain marks from
the first $L$ upward jumps at each height. Excess crossings
are bounded by downward crossings, costing $\le\theta J$.
Average marked mass remains $\ge\alpha^2/4$. Transform heights
in each row and cell by the cumulative retained level mass,
$L\theta$-Lipschitz into $[0,M_a]$ with transformed marks
of unit density. Own downward variation is $\le L\theta J$,
upward jumps total $\le L+L\theta J\le2L$.

Three independent rows have expected common mass
$\ge u=(\alpha^2/4)^3$ by Jensen. On one row's pieces another
row's exceptions have expected count $\le(1+A)\kappa J$.
After cutting at them, expected upward variation in that
other row's heights is $\le L\theta(2H+2+A\kappa J)+2LA\kappa$
by independence. Put $R'=10^4(1+A)J_0/u$,
$M=\lceil L+2R'+1\rceil$, $s=u/(10^6 M^3)$.
Make expected variations $\le u^2s/10^5$ and
$L\theta J\le us/1000$. By Markov choose common mass $\ge u/2$,
all six counts $\le R'$ and variations $\le us/1000$.

Discard cells of own downward or foreign upward variation
$>sM_a$, losing $\le9u/1000$. Marks on intact own cycles cost
$\le3L\theta J$ by telescoping and unit density. On column cycles
upward variation per coordinate integrates to
$\le L\theta(4+\theta J)+2L\theta$ by the physical bound and
$z_P(y)\le2$. Requiring $\le sM_a$ in all three costs
$\le2100L\theta J/(\alpha s)\le u/100$. All choices are polynomial
since $t$ is. Some cell retains $\ge uM_a/3$ with $\le M$ pieces
per row after foreign cuts, preserving marks since column cycles
avoid exceptions. Fix three pieces retaining $\ge uM_a/(3M^3)$.
Two columns differ by $>10sM_a$ in all marked levels since one
excludes $\le60sM_a$. Cycle heights lie within $sM_a$ of their
marks in each coordinate. Each row orders its marks increasingly
on its own piece and oppositely on both others. Three orders
cannot be pairwise opposite.
\end{proof}

\begin{lemma}\label{shadow-cells-th:main}
Under the hypotheses of Lemma~\ref{adaptive-price-insert} at error
$\epsilon/2$, allow vector labels $\|c_e\|_2\le z_P(e)$ after
$P,y'$ are known. Except on probability $\eta$ over $P$, we can
sample a new packet $Q$ with
\[
\|c(Q)-c(P)-c(Y)\|_2\le\epsilon,\qquad
\Pr[Q(v)\ne P(v)\mid P,y']\le\kappa\quad\text{for every row }v .
\]
If $Y$ avoids a set of vertices and every arc crossing its boundary
costs at least $\sigma>0$ in $z_P$, we can leave those vertices
fixed. In the thresholds replace $1/\beta$ by a polynomial in
$\log(2N),1/\epsilon$ and, for this last assertion, $1/\sigma$.
Here $N$ includes the rational input size.
\end{lemma}
\begin{proof}
Take $\beta<\sigma$ when protecting a set. No switch crosses its
boundary, so dropping internal switches only decreases the error.
All changes on a physical arc have the same sign. Thus total
switch cost is at most $z_P(Y)+\epsilon/2<2$. Give dummies zero
labels and lengths. Apply Lemma~\ref{fractional-marginals-th:upper}
on the residual graph with lengths $(z_P(e)+z_P(E_v))/2$,
labels $(c_e-c(E_v))/2$ and accuracy $\epsilon/4$.
Zero marginals keep the protected set fixed. Undoing the
scaling adds at most $\epsilon/2$ to the error.
Summing arc marginals at a row gives the probability bound.
The layered program has polynomial size and basic solution bit
length, so an inverse polynomial in the stated parameters suffices.
\end{proof}

For any price $a$, the extra label $(1-2P_e)a_e$ measures
$d_a(Q,P)$ exactly. We will use this to bound movement in the
same rounding step.

\proofunit{continuous-prices}{Combining lists of paths}
Take $0<\epsilon,\eta<1/4$ unless stated otherwise.

A list consists of disjoint paths, with private terminal stubs
as needed. A completion connects prescribed starts to ends by
disjoint paths in any pairing.

\begin{lemma}\label{continuous-prices-th:dual}
Let lists have $k$ path slots altogether, reference vertex
loads $\le u$ and path costs $\le1$ in a fixed price $g\ge0$.
For $u$ sufficiently small inverse polynomial in $k,1/\epsilon,1/\eta$,
every subcollection admits completion within input cost plus
$\epsilon$, outside events each on $\le3$ lists of summed
product probability $\le\eta$.
\end{lemma}
\begin{proof}
Repeated terminals cost $\le2k^2u$. Split vertices at unit
capacity, leaving all other arcs including free source and
sink connections unbounded. Minimize cost plus $c=2k+2$ per
missing path. For a failed subcollection of $r$ paths $P_i$,
integrality gives optimum $>\sum g(P_i)+\epsilon$. Duality and
clipping give potentials $p\in[0,c]$ from zero at start entrances
to $c$ at end exits with
\[
p_v^--p_u^+\le g_{uv},\qquad
M=\sum_v d_v<rc-\sum_i g(P_i)-\epsilon,\qquad
d_v=(p_v^+-p_v^-)_+ .
\]
Follow $p$ minus prefix cost $f_i$ on $P_i$. For each
$t\in(0,c-g(P_i))$ join its first upward crossing to its last
at sites $(v,h)$ with $p_v^-<h=t+f_i(v)<p_v^+$.
Both endpoint maps are nondecreasing in position, injective
and length preserving by translation. Weight incidences by
reciprocal site degree, counting loops twice. Integrated weight
is $\le M$, so edges of weight $<1$ have mass $>\epsilon$.

At one end a first of $A$ may coincide with a last of $C$,
a direct contact $x$ of distinct paths involving the edge.
Otherwise both degrees are $\ge2$, one $\ge3$, with only first
incidences at one end and last at the other, since a loop without
direct contact is isolated. Thus its path $C$ shares first $x$
with a first of $A$, last $y$ with a last of $B$, for distinct
$A,B,C$. Fix pattern and slots retaining mass $s=\epsilon/(10k^3)$.
Each recorded level has density $\le1$. Meeting paths belong
to different lists. On each projected relation below fix an
extending witness per tuple. Put $a=s/10^4$,
$U=\lceil2+(kc+k)/a\rceil\lceil2+1/a\rceil$,
$b=s/(10^4U)$, $\tau=sb^4/100$, $\Delta=\tau/10^5$,
and bin prefix costs at mesh $\Delta$.

If no tuple of recorded bins carries mass $\tau$, some record
on $R$ meeting $S$ has mass $s/8$ in bins lighter than $b$,
since $\le b^{-4}$ tuples use only heavier bins. Order that
mass by level on $S$. Extreme quarters are separated by $s/16$.
In each retain $\ge s/(32U)$ in one bin each of cumulative
downward variation on $R$ and prefix cost on $S$ at mesh $a$
(variation $\le M+1$). This meets four fine bins on $R$.
In the middle two choose a guide before a target on $R$ in
the first quarter, after in the last. Both bins lie inside
the variation bin.

For fixed $R$ another $S'$ repeating both guide bin numbers
on $R$ and coarse prefix bins on $S$ connects its guides
in quarter order. In the first witness they go from entrance
$\le h_1+a$ to exit $\ge h_2-a$ for target heights $h_i$ by
downward variation. Yet $h_2-h_1$ exceeds the target prefix
difference by $\ge s/16$ and this segment costs at most that
difference plus $4a$. Thus $d(S')>a$, of probability $\le ukc/a$.
For projected probability $z$ and $m$ signatures, two independent
columns repeat with probability $\ge z^2/m$.

Otherwise fix bins of mass $\ge\tau$. Draw two rows carrying
$A$ and possibly $B$ and three columns carrying $C$ from the
reference product, retaining within-list dependence. All six
incidences occur with probability $\ge z^6$ by Jensen twice.
Sample contacts independently per entry from these bins. Given
full incidence and columns, row orders of $x$ agree with
probability $\ge1/6$, breaking ties by index. At each earlier
$x$ in its row an entry's entrance potential is $\le h-39\Delta$
for its own height $h$ except on conditional loss
$12\cdot40\Delta/\tau$. Indeed adjusted potential there is below
the first level, of density $\le1/\tau$ fixing all other samples.
After a last crossing exits have at least its height. Require
foreign row and column paths to avoid each entry's contacts
and have $d$-sum $\le\Delta$, excluding ties at unconditional
loss $O(u(1+kc/\Delta))$.

Label columns in common row order. For direct contacts two
columns, say $1,3$, order rows alike, say $a,b$. In entry
$(a,3)$ travel from $x_{a1}$ along $C_1$ to $x_{b1}$ then
along $A_b$ to $x_{b3}$. Costs and charges total $\le4\Delta$
yet potential rises $\ge39\Delta$. For paired contacts name rows
in order on $C_1$. Height at $y$ is $h+g(C[x,y])$, segment
costs differing across entries by $\le2\Delta$. Hence $y_{a2}$
precedes $y_{a3}$ on $B_a$ or $C_2[x_{a2},y_{a2}]$ contradicts
the slack for $(a,3)$. Travel as before to $x_{b3}$. If after
$y_{a3}$ use $(a,3)$ and its last crossing. Otherwise continue
on $C_3$ to $y_{a3}$ and use $(a,2)$ and the last crossing on
$B_a$. This adds $\le g(C_2[x,y])+3\Delta$ including charges.
Both contradict the slack. Thus $z^6=O(u(1+kc/\Delta))$.
Slot, signature and bin counts are polynomial.
\end{proof}

\proofunit{layer-compress}{Selecting a crossing}
Under a subprobability law each sample $C$ gives a binary profile
from one to zero with $m$ ordered drops $x_j$, read just before
dropping. Let $\mu$ sum their distributions with largest atom $e$.
Tests add independent shared data and private seeds. Given shared
data there are $\le M$ classes, each testing one original rank
$j$. Left donors for $C$ are samples $U$ of the class with $x_j(U)<x_j(C)$
and profile $C$ one at $x_j(U)$. Right donors use $>$ and zero.
A rank is good if except on probability $\kappa$ over added data,
each applicable class has donor mass $\ge\delta$ both ways,
including seeds.

\begin{lemma}\label{layer-compress-lem:two}
For a fixed number of ordered test families, off mass $\lambda$
some rank is good for all. Each threshold $\delta$ can have
reciprocal polynomial in $m,1/\lambda,1/\kappa$ and class
bounds up to that family. Require $e$ inverse polynomial last.
\end{lemma}
\begin{proof}
For one family allow a subset and common subinterval with
profiles $q_C$ from one to zero retaining a sublist of drops,
differing on $\mu$-mass $\le r$. Keep original tests. Require
$\delta+e+r\le D=\lambda\kappa^2/(10^7m^2M^2)$. Suppose mass
$>\lambda$ has all retained ranks bad. Mark minus for left
failure probability $\ge\kappa/2$, plus otherwise. Fix first
minus or, for all plus, last plus index. Averaging fixes shared
data and a class witnessing failure on mass
$b\ge\lambda\kappa/(4mM)$. For minus compare the first quarter
in rank order with the last half. For each latter sample,
apart from first-quarter mass $\delta+me+r<b/8$, the earlier
position is no drop and has $q_C$-value zero. Fix a position
working for mass $\ge b/4$. The last retained drop before it
is plus, with $q_C$ staying zero until there. Fix its index,
remove seeds and repeat averaging for right failure, retaining
$\ge b\kappa/(8mM)$. A first-quarter sample now has right donors
throughout the last half except mass $e+r$, a contradiction.
For all plus apply this directly after the final drop.

For more families take $D$ for the first with loss $\lambda/2$.
Partition into $O(1+m^2/D)$ consecutive bins of $\mu$-mass
$\le D/(4m)$. In each bin changing from one to zero apply
induction to restricted profiles for the remaining families,
dividing $\lambda/2$ among bins. Keep one such good drop there.
Compress each bin to its net transition, preserving bins without
drops. The discrepancy is $\le D/4$ since $\le m$ bins have
drops. Apply the first-family argument with $\delta=D/4$.
\end{proof}

\proofunit{layer-asym}{One list at an occupied linkage}

The old row $Y$ has $\le L$ disjoint paths and arbitrary
disjoint cycles. The independent fresh column $C$ has $\le K$
paths. Their vertex loads are $\le\rho,u$ respectively.
Split vertices, reverse occupied internal arcs, add reversals
of occupied physical arcs and fix old stubs. Arc-disjoint
residual paths pairing fresh stubs give a completion by
conservation. For fixed $g\ge0$ with $g(Y),g(C)\le1$ set
$\bar g=g$ on forward copies and zero elsewhere. Allow a
row-dependent probability toll $l$ on nonstub residual arcs.

\begin{lemma}\label{layer-asym-th:asym}
For $A\ge1$, $0<\gamma,\theta<1/4$, except on probability $\theta$
a residual routing costs at most $\bar g(C)+\gamma$ in
$\bar g+(A/\rho)l$. Sufficient reciprocals for $\rho$, then $u$,
are polynomial in $K,L,A,1/\gamma,1/\theta$, for $u$ also in $1/\rho$.
\end{lemma}
\begin{proof}
Call these scales ordinary and enlarged, using reciprocal
bounds for small parameters. Set $c=4,\lambda=A/\rho$.
On failure minimize cost plus $c$ per missing path at unit
capacities, including fresh stubs to common source and sink.
For $r$ paths duality as in Lemma~\ref{continuous-prices-th:dual}
gives distances $D\in[0,c]$ from $0$ to $c$ with
\[
a_e=(\partial D(e)-\bar g_e-\lambda l_e)_+,\qquad
\sum a_e<rc-\bar g(C)-\gamma ,
\quad \partial D(uv)=D(v)-D(u).
\]
Positive charges lie on $\le K$ paths nondecreasing in $D$
by complementary slackness after deleting cycles. Old downward
variation is bounded by $\lambda+Kc$ from reversals. On original
arcs $\partial D\le\bar g+z$ where $z=\lambda l+a$ on forward
copies and $z=e=(\partial D)_+$ on unavailable internal arcs.
Thus $\sum z\le Z=10((K+L+1)c+\lambda)$ by telescoping.
On any other row's path variation is $\le2(Z+1)+c$.
Use zero data on successes.

\paragraph{Paying for crossings.}
Read $\ind[D<s]$ along $Y$ and $\ind[D-f<t]$ along fresh
paths with prefix price $f$ in $\bar g$, $0<t<c-\bar g(\text{path})$.
The latter go from one to zero. Available drops cost level
length $\le a+\lambda l$, tolls averaging $\le\lambda u$ in total.
At an occupied vertex a drop contacts an old drop at $s=t+f(x)$
for entrance $x$, preserving measure by translation and without
repetition by disjointness.

On cycles with reverse toll $\mu(U)=\lambda l(U^{-1})<\tau$
match contacts to distinct rises at that level. Pay by reverse
$a$, tolerating remainder $\le\mu(U)$ per cycle. Cut other
cycles at a physical arc. Split these and old paths greedily
into intervals of reverse toll $\le\Delta$, $g$-cost $\le\omega$,
cutting expensive arcs. Their count is enlarged polynomial,
independent of column. Discard columns hitting cut vertex arcs
at cost $\le u$ times this count.

Tolerate contacts on intervals of variation $<\alpha'$.
Else match as before. With $q$ rises, excess means $q+1$
contacts, every drop a contact and profile from one to zero.
If $q>K$, double one rise without $a$ charge, possible since
charged reversals lie on $K$ monotone paths. Total toll payment
is $\le2Z\Delta/\alpha'$. Otherwise leave one of $m=q+1\le K+1$
contacts unpaid by Lemma~\ref{layer-compress-lem:two} on that
interval and count with column law and $ds/c$. Contact atoms
are $\le u$. Discard unpaid levels on rank failure for tests below.

Discard fresh path-levels with any paid or failed drop. If
failure exceeds $\theta$, one slot retains mass
$\ge b_0=\gamma\theta/(2Kc)$ under $dt/c$ with only tolerated
or good unpaid drops. Indeed failed pairs supply length
$rc-\bar g(C)$ against disjoint forward and reverse charges.
Keep remaining losses below $\gamma\theta/2$ taking $\Delta$
small after $\alpha'$, rank losses after interval count, $u$ last.

\paragraph{Three contacts.}\label{unit:layer-transfer}
Query the first drop, the last before a designated zero entrance,
or the first after a one entrance (undefined at a drop). Allow
the column and data independent of queried row and level to
designate it. Answers are nondecreasing in $t$ by first crossing
or reading backwards. Tolerated answers have arbitrarily small
probability on the enlarged scale.

Indeed small cycles of variation $\ge\alpha$ cost $\le Z\tau/\alpha$.
On others let $a_C(U)$ denote tolerated answer length. For
expected total $b$, three independent columns on one row give
\[
\E\sum_U\min_j a_{C_j}(U)
\ge\E_Y\sum_{\mu(U)>0}(\E_C a_C(U))^3/\mu(U)^2
\ge b^3/\lambda^2 .
\]
Requiring each column's $z$ on the other two $\le\alpha$ costs
$\le6cuZ/\alpha$. If $b$ exceeds threshold fix common length
$\ge b^3/(2\lambda^2)$. Sample a cycle by common length and one
uniform queried level there per column. Marginal densities are
at most reciprocal common length by uniqueness. For $\alpha$
small two samples can differ by $\ge10\alpha$ in each column.
Two columns order levels and hence contacts alike. In the first
column's $D$ later exit exceeds earlier entrance by $\ge10\alpha$
plus intervening $\bar g$-cost. Moving endpoints to the second
column on the two cycles loses $\le2\alpha$. Its segment thus
costs $\ge7\alpha$ more by the $\partial D$ bound. Interchanging
columns contradicts this. Choose $\tau$ after $\alpha$.
For low-variation intervals, if query length exceeds $12\alpha'$
record interval indices for two levels separated by $10\alpha'$.
For probability $p$ and $M$ records two columns repeat with
probability $\ge p^2/M$. The same comparison gives
$p^2/M\le2uZ/\alpha'$. Choose $\alpha'$ before $\Delta$, $u$
after $M$.

Six independent rows and levels on a common column survive with
probability $\ge b_0^6$ by Jensen. At row six's first drop
three earlier rows agree. For zero take their last drops $b_i$
before it. If row $i$ is zero at $b_j$ for $i<j$, take its last
drop before $b_j$, then $b_j$ and row six's drop. Otherwise
the $b_i$ decrease with earlier indicators one at later contacts.
For one reverse order and interchange bits. Thus a fixed recipe
of inverse ordinary probability gives $x_i<x_k<x_l$ on the slot
with earlier profiles zero at later contacts, or the reflection.
Later contacts use no earlier row. Exclude tolerated answers
and occupation by earlier rows at later positions, the latter
costing $O(\rho)$. Require $|D_r(x_s)-f_r(x_s)-t_r|\ge100\omega$
for $r<s$, losing $\le200\omega/c$ each by independence of $t_r$.
Take $\omega$ small on the ordinary scale. In reflection reverse
orders, negate distances and levels and reverse prefix differences.
Read foreign entrance values at vertex arc midpoints.

\paragraph{Connecting segments on different columns.}
Call $k,l$ helpers and earlier rows testers. Fix each helper's
recipe rows, leaving columns and levels random. On each interval
use the cumulative mass just before each point for queried
contact $x$, before comparisons and rank choices. Atoms are
$\le u$, so coordinate width $d$ carries mass $\le d+2u$.
Charge arcs at tails.

Require tester forward $a_r$ on the helper $\le\omega$, of mean
$\le Kc\rho$. Choose six decreasing widths $d_1,\ldots,d_6$
with enlarged reciprocals. Within radius $d_1$ of $x$ require
forward $\lambda l_r$ totaling $\le\omega$, of mean
$\le(2d_1+2u)\lambda$ over all intervals since toll precedes
column. On the last helper stop at $x$.

Call a tester near if neighborhood $e_r$-mass is $\ge4\omega$,
strictly before $x$ on the last helper. In the middle use
positive occupied increments of $D_r$ clipped to
$[T_r+20\omega,T_r+40\omega]$, $T_r=s_r+\bar g_r(C[x_r,x_k])$,
$s_r=t_r+f_r(x_r)$. Duplicate $i$ by an independent row and
seed $j$ giving the same triangle and middle predicates.
Jensen given column and other rows and seeds retains inverse
ordinary probability since there are $\le7$ monotone types.
Include tester $j$. The five predicates admit a consecutive
pair $d=d_b,d'=d_{b+1}$ with each near at $d'$ or not near at
$d$. Without near testers keep representative $x$. Forward
travel in its width-$d$ bin increases tester distances by
$\le7\omega$ by the three charges and $g$-cost, using clipped
distances in the middle and ending at $x$ on the last.

Otherwise replace $x$ within $d'$. In the middle sample by
clipped $e_j$ taking exit $v$, hence $D_j(v)\ge T_j+20\omega$.
On the last helper draw an independent row $p$ on this column.
For $e_p$ mass $\ge4\omega$ sample from its last $\omega$ mass
taking entrance $v$, else return absence. Require
$D_r(v)\ge D_r(x_l)-7\omega$ for $r=i,j,k$ at inverse ordinary
probability factor. Indeed fixing helper data and column, mark
the reverse quantile of mass $2\omega$ on each near row.
Outside probability $\zeta$ a near tester has probability
$\ge\zeta$ of another near row with quantile at least as late
by the upper-tail bound. Apply separately before restrictions
and use the latest quantile. With probability $\ge\zeta$ sampling
leaves $\le2\omega$ mass per near tester. Exclude equality at
positive increments by forbidding tester occupancy at $v$,
costing $\le3\rho$ before restrictions since sampling ignores
testers. Others leave $\le4\omega$, proving the bound. Choose
$\zeta$ small relative to replicated probability.

\paragraph{Using the replacement.}
On replacement row $r'=j,p$ split paths and cycles above
$\omega$ in $g$-cost or reverse toll into pieces with both
internal costs $\le\omega$, isolating heavy steps. Their count
is enlarged polynomial. Keep small cycles whole. On each piece
$\sum e_{r'}\le c+1+Kc$ by reversals. Given $r'$ and column,
its selection probability is $\le\rho(c+1+Kc)/\omega$, since
the helper must visit the sampled vertex of sampling weight
$\le e_{r'}(v)/\omega$. Thus each arc lies on the selected
piece with probability $\le\rho^2(c+1+Kc)/\omega$ given column
and remaining testers (only $i$ in the middle). Require each
such tester's $z_r$ on it $\le\omega$, losing an ordinary
multiple of $\rho$ since $\rho Z$ is ordinary. Require own
middle reverse $a_j$ totaling $\le\omega$, costing
$\le Kc\rho(c+1+Kc)/\omega^2$ by the first bound. Forward travel
thus increases tester distances and decreases own middle distance
by $\le2\omega$ each. Small cycles allow either order, so order
by original contact. Heavy singletons give identical representatives.

On small cycles $\sum_U e_{r'}\le\mu(U)+\sum_{U^{-1}}a_{r'}$.
Discard sampled portions above $\mu(U)$, marking excess before
observing the helper at loss $\le Kc\rho/\omega$. Even fixing
rows and column, selection probability is now $\le\mu(U)/\omega$.
Toss a fair coin between using the original kernel restricted
to path pieces and choosing $U$ with mass $\mu(U)/\lambda$
before the column, sampling conditionally inside afterwards.
Fill deficits by nulls. This dominates the retained experiment
up to $2(1+\lambda/\omega)$ per helper.

Fix rows and auxiliary choices. In a tested column's distances
a random donor's original and replacement contacts differ by
$\le\omega$ except on mass $\le(2d'+4u)(2(Z+1)+c)/\omega$
per interval. Integrate absolute variation since each traversed
arc lies within $d'+u$ of the contact in mass coordinate,
including one vertex displacement. Likewise representative atoms
are $\le2d'+4u$.

\paragraph{Comparing the orders.}
Fix recipe, orientation and width gap. Classify augmented
columns by the four interval indices, drop counts, ranks,
unpaid eligibility, prescribed comparisons and travel bounds,
width-$\omega$ bins of successive fresh segment costs in
$i,j,k$'s own prices, and each helper's width-$d$ bin or
replacement piece (one symbol per prechosen small cycle).
Omit all conditions depending on rank selection. Class count
$M$ is enlarged polynomial in $1/d$, independent of $1/d'$.
For each anchor, old and fresh levels are equivalent seeds
within classes. Rank determines contact at $s$, query at $t$,
and $s=t+f(x)$ preserves measure fixing other seeds. Thus
Lemma~\ref{layer-compress-lem:two} applies with other rows
and preliminary choices shared, prechoosing any anchor cycle
from its row alone.

Write $k(U),l(U)$ for ordered representatives. Per class put
$I(C)=\Pr[k(V)>k(C),\,l(V)<l(C),\,V\text{ in class}]$.
Test $E=\{I\le\tau_0\}$ at $k$ if unreplaced and $j$ otherwise.
Test at $i$ in consecutive middle-order bins of mass
$\le\tau_0/2$ in the full class, numbering $O(1+1/\tau_0)$
for atoms $\le\tau_0/4$. Left donors at anchor $r$ start at
$D_r(x_r(U))<s_r(C)$ (right donors with weak inequality in
reflection). Discard donors and inversions failing displacement
or charging $z_r>\omega$ along their fresh path, the latter
costing $\le uZ/\omega$ per tester.

For $C\in E$ first-test donors $U$ travel from $x_r(U)$ to
$x_l(U)$ with distance increase at most tested price plus
$3\omega$. If $l(U)\le l(C)$, displacement, piece travel and
endpoint bound reach the distance at $x_l(C)$ within another
$10\omega$, contradicting the $100\omega$ margin.
Also $k(U)<k(C)$ by donor order when $r=k$. When $r=j$ travel
to $x_k(U)$ and its representative gives $D_j\le T_j+3\omega$
versus $\ge T_j+20\omega$ at the tested representative.
The own decrease bound forces this order or contradicts travel
on a cycle or singleton. Thus $C$ counts in $I(U)$ with
$U\in E$. For first threshold $\delta_c$ integration bounds
tested mass by $2\tau_0/\delta_c$ per class.

For $C\notin E$ take a second-test donor $U$ and clean inversion
$V$ counted in $I(C)$ beyond the donor's bin, possible by its
mass bound. The first segment gives $D_i(x_k(U))\le T_i+2\omega$,
hence $D_i(x_k(V))\le T_i+40\omega$. Indeed on a replacement
travel forward with both displacement comparisons. Otherwise
the clipped increase $\le7\omega$ cannot cross the $20\omega$
interval. Follow $V$'s second segment at tested price plus
$2\omega$. Since $l(V)<l(C)$ the last comparison costs
$\le10\omega$ more, contradicting the $100\omega$ margin.
Negating distances and reversing orders yields the reflected
contradiction.

Choose $\rho$ small to preserve inverse ordinary probability
after replication, tail restriction and losses involving
occupancy, own reversals, excess and $\rho^2Z$. Fix $d_1$
for static tolls. Auxiliary sampling divides the lower bound by
at most $[2(1+\lambda/\omega)]^2$. Choose rank failure allowances
accordingly, summing over intervals, counts, ranks, roles and
recipes by level translation. Failure of \emph{any} applicable
class needs no class count. Per gap in order fix $\delta_c$
given $M$, then $\tau_0$ making $2M\tau_0/\delta_c$ negligible,
then the second threshold. Choose $d'$ for atom and displacement
bounds below one hundredth of both thresholds and $\tau_0$.
These are ten ordered families. Finally decrease $u$ for all
query, interval, rank, tie and foreign charge bounds. Remaining
positive mass contradicts the comparisons.
\end{proof}

\proofunit{layer-free}{Several lists at one linkage}

Write $U_Y(F)$ for vertices whose incoming or outgoing decision
changes, including changes of use. In $w(U)$ count both directions.

\begin{lemma}\label{layer-free-th:main}
Take $Y$ and $h$ fresh lists with respective reference loads
$\le\rho,u$, path counts $\le L,K$, each of $g$-cost $\le1$.
Assume domination by $D$ times the reference product on the
row and up to three lists. Fix row-dependent price $\pi\ge0$
on $Y$ totaling $\le1$. Outside probability $\eta$ each fresh
subsum $X$ admits a completion $F$ retaining old and selected
terminals with
\[
g(F\setminus Y)+(h+1)\pi(Y\setminus F)/\epsilon
\le g(X)+\epsilon .
\]
Equal loads sufficiently small inverse polynomial in
$K,L,h,D,1/\epsilon,1/\eta$ suffice. For a row-dependent
vertex probability $w$ we may require $w(U_Y(F))\le\rho/A$,
$A\ge1$, with $\rho$ sufficiently small inverse polynomial
also in $A$, then $u$ also in $1/\rho$.
\end{lemma}
\begin{proof}
Charge $w_v$ on reversing the used outgoing arc or on
the forward internal arc at unused vertices. Old ends remain.
Add incoming tolls similarly to obtain $w'$. Use
$b=\bar g+(h+1)(\pi/\epsilon+Aw'/\rho)$ with $\pi$ on reversals.
For $C$ drawn from the uniform mixture of fresh references
allow discard or residual routing of $b$-cost
$\le\bar g(C)+\epsilon/(2h)$. Per row minimize discard probability
plus maximum nonstub load divided by $\xi$, randomizing routings.
Minimax replaces maximum load by worst expected probability
toll. Average this toll with $\pi,w'/2$ in Lemma~\ref{layer-asym-th:asym},
using error $\epsilon/(2h)$, exception $\delta/2$ and parameter
$6(h+1)(A+1/\epsilon)+12/(\delta\xi)$. This pays $b$ and bounds
test toll by $\delta\xi/2$ on success. Thus the minimum averages
$\le\delta$ over reference rows and is always $\le1$ by
discarding, giving load $\le\xi$ per row.

Apply independently. Actual discards cost $\le Dh^2\delta$.
Given the row, mixture outputs (discards empty) have load
$\le\max(u,\xi)$ in the residual line graph with private stubs,
omitting common source and sink. Charge $b/2$ on entry, so paths
cost $\le1$. Apply Lemma~\ref{continuous-prices-th:dual} with
error $\epsilon/4$, exception $\eta/(2Dh^3)$. Events use $\le3$
draws so integrating over rows and transferring to actual inputs
costs factor $\le Dh^3$ including routing seeds. Choose $\xi$
accordingly and $\delta=\eta/(2Dh^2)$ before one-list thresholds.
Cancellations only reduce cost. Without change bounds use $A=1$
and both loads below the smaller threshold, keeping the original
upper bound for $\rho$.
\end{proof}

\proofunit{layer-changes}{Rerouting under a height bound}

Use packets of paths and cycles, one old $O$ and $k$ fresh
of sum $Z$, with $\le K$ open paths altogether. Given $O$
assume domination on up to five fresh positions by $D$ times
their reference product, using actual old law in product averages.
For labels $b$, weights $a,z,\ell\ge0$, potential $p$ and
height $h\in[0,W]$ suppose
\[
\|b\|+a\le z,\quad \|b+\partial p\|+a\le\partial h+\ell,\quad
\E_{\rm prod}(z+\ell)(O+Z)\le B,\quad
\E\ell(Z)\le\epsilon\eta/10^6 .
\]
Write $d_a$ for weighted absolute difference with multiplicities.

\begin{lemma}\label{layer-changes-th:main}
For sufficiently small old and fresh reference loads $\rho,u$ one can
preserve inputs and return failure on mass $\le\eta$ or completion
$F$ with
\[
\|b(F)-b(O)-b(Z)\|+d_a(F,O+Z)\le\epsilon,\qquad
\Pr[v\in U_O(F),\ \mathrm{success}\mid O]\le\rho/A .
\]
Reciprocals polynomial in
$H=100+K+k+D+B+\log(2NW)+1/\epsilon+1/\eta+A$
suffice, for $u$ also in $1/\rho$. Here $N$ bounds graph
size, $B,W,D,A\ge1$, $\epsilon,\eta\in(0,1/4)$.
For rational data, the one-norm and polynomial $W$, time is
polynomial in explicit size, $H,1/\rho$.
\end{lemma}
\begin{proof}
Fix an old-dependent vertex probability $w$. We seek error
$\le\epsilon/2$ and $w(U)\le\eta\rho/(4A)$ outside mass $\eta/2$.
Call polynomial bounds in $H$ ordinary.

\paragraph{Cutting by height.}
Bisect $[-s,2W-s]$ to depth
$J=\lceil\log_2(10^8 NW(K+1)/(\epsilon\eta))\rceil$
with $s$ uniform in $(0,W)$. Interpolate arcs and weights
linearly, keeping flat arcs whole. Give cuts private stubs
indexed by arc and boundary, including both ends of traversing
wires. This preserves domination and loads. Restoring cuts joins
solutions. Discard $(z+\ell)(O+Z)>V=1000DB/\eta$ at loss
$\le\eta/1000$. A boundary is bad above $C$ downward crossings
for ordinary $C$ chosen below. Upward counts exceed downward
by $\le K$, so good boundaries give $\le Q=3K+4C+1$ open pieces.

Per slab round packet $z$-costs up to dyadic powers $Y_i$ with
floor $2^{-J-\lceil\log_2(k+1)\rceil}$, recording zero above $V$.
Index $O$ by zero. Set $Y=\sum Y_i$, bin count $R=O(J+\log(2Vk))$,
$\theta=\epsilon\eta/(10^8D(B+1)(J+1))$, $\tau=\theta/(100(k+1))$.
Per level $\sum_I\E_{\rm prod}Y\le2B+2$.

\paragraph{Local estimates.}
Apply Lemma~\ref{layer-free-th:main} at each dyadic scale, emptying
inputs separately above scale or $Q$ open pieces. Keep cycles
only in the distinguished packet. Unless distinguishing fresh,
normalize $w$ on original vertices in $I$ to require change
price $\le w\{v:h(v)\in I\}\eta\rho/(10A)$. Incident pieces
determine decisions. Error is bounded by edit against all
inputs weighted by $\|b\|+a$ or $\|b+\partial p\|+a$ since
terminals determine potential sums.

With $O$ distinguished, price $z/\max Y_i$ and tolerance $1/8$
give $z(F_I)\le2Y$, hence edit $\le3Y$.
When $j$ dominates ($Y_i\le\tau Y_j$ for $i\ne j$),
distinguish $j$ with forward and deletion prices $z/Y_j$,
tolerance $\theta/10$. Added and lost costs are each
$\le(k\tau+\theta/10)Y_j$. Including other inputs gives edit
$\le\theta Y$. For fresh $j$ use equal load bounds by joint
domination on four packets.

For width $q\le1$ let $L_0,L_1$ be old and fresh $\ell$-costs,
$Z'$ the fresh open sum. On $O_I$ put $\pi=\ell+2(\partial h)_+$,
total $\le2Kq+3L_0$ by clipping paths to $I$. Double $q$ to
first $r\ge q+L_0+L_1$. Normalize forward $\ell$ and deletion
$\pi$ by $(2K+4)r$. Tolerance $\xi_0/(4K+8)$ with
$\xi_0=\epsilon\eta/(10^7(V+1))$ gives
$\ell(F_I\setminus O_I)+\pi(O_I\setminus F_I)
\le\ell(Z')+\xi_0(q+L_0+L_1)$.
Added height equals lost height plus $\partial h(Z')\le Kq$.
Hence shifted edit is $\le(2K+1)q+2L_1+\xi_0(L_0+L_1)$,
including omitted cycles by telescoping.

\paragraph{Stopping.}\label{routing:prune}
We will reuse this rule on a second binary tree in
\unitref{laminar-edits}. Set $p_0=\theta\tau/(100D(k+1)R)$,
$p_f=\min(p_0,\epsilon\eta^2\rho/(10^6AD(k+1)(R+1)(J+1)))$
and $\xi=\theta p_0/100$. A bin is rare below reference
probability $p_0$ for old and $p_f$ for fresh.
Local failures per slab cost $\le\xi$ by union over polynomially
many tests. Jointly with a nonrare fresh parent bin of mass
$p$ they cost $\le\xi p$. Condition that reference on this bin.
Given $O$ restrict actual law to it, divide by $Dp$ and fill
deficit by the new product. Four-position domination with
factor two follows from the five-position hypothesis. Use
failure tolerance $\xi/D$ and multiply back, decreasing $u$
last for load $u/p_f$.

Reject root failure. Stop at rare bins using dominance if a
rare bin dominates, else $3Y$. Also stop with $3Y$ if either
child fails. At bad midpoints or leaves use the width estimate
for $q\le1$, otherwise $3Y$. Restore wires at vertex-free leaves
at zero edit, feasible by the first test. Else recurse.

Only rare dominant fresh stops charge unrestricted change
price, averaging $\le2(J+1)DkRp_f$ by conditioning on $O$
and summing slab prices per level. Other prices sum to
$\le\eta\rho/(10A)$. For nondominant rare $i$,
$Y\le(1+1/\tau)\sum_{j\ne i}Y_j$. Pairwise domination bounds
expected $Y$ there by $(1+1/\tau)D(k+1)Rp_0\E_{\rm prod}Y$
per node. For child failures at nonrare bins use
$Y_0\le\E_{\rm prod}Y_0/p_0$ and fresh joint bounds $\xi p$
summed against bin values. Without conditioning on reaching
a node these charges and dominance give expected edit
$\le10\theta D(J+1)(2B+2)$.

Downward counts integrate to at most $\ell(O+Z)$ so uniform
shifts give expected total width at bad midpoints $\le2JDB/C$.
Each unit costs $\le2K+1+3(2V+2)$ apart from length terms.
Take $C=\lceil10^8(K+V+1)(J+1)DB/(\epsilon\eta)\rceil$.
Leaves containing vertices cost $\le(2K+1)2NW2^{-J}$ in
width. Length terms sum to $\le2\ell(Z)+\xi_0 V$ over
disjoint stops. Markov's inequality for edit and price
gives the desired bounds including root and overflow losses.

\paragraph{Computation.}
Minimize either edit plus $(2A\epsilon/\rho)w(U)$ by
minimum-cost flow, since both costs are affine on binary
decisions. Compare stopping to summed child optima on this
polynomial tree. Between shifts placing vertices on boundaries
each fixed solution has affine cost, so one-sided endpoint
limits suffice. Accept cost $\le7\epsilon/8$ at rational interior
shifts, possible outside mass $\eta/2$ by the preceding bound
$\epsilon/2+\epsilon\eta/2$. This ensures $w(U)\le\rho/(2A)$.

For any law on pairs $(O,v)$ take $w$ conditional on $O$ and run
the algorithm per input atom. Success and change probabilities
given $O$ thus average $\le\rho/(2A)$ over pairs. Being ratios
of sums of fixed input masses, they have polynomial bit length.
Minimax as in \unitref{fractional-marginals} enforces all bounds
while preserving the failure estimate.
\end{proof}

\section{Implementing a prescribed sum}\label{sec:kernel}
\label{unit:layer-vertices}

Lists stored at matching $B$ are applied at a later $O$. We will
reserve short cycles for corrections and use the preceding rerouting
lemma in the directions where these cycles have too little variation.
Fix disjoint row blocks $L$ with columns $B(L)$. Let $I(O)$
denote internal nonreference arcs, including parallel alternatives
as loops. Give these arcs labels $c_e\in\R^d$ modulo one and
lengths $l_e=m(z_e+z_{B(v)})\ge\|c_e\|_\infty$ in row $v$
for $m>0$, price $z\ge0$. Pad with zero if needed so $d\ge1$.

\begin{lemma}[Conditional implementation]\label{ker:main}
\label{layer-vertices-th:conditional}
Take one or two lists with $k$ positions and summed reference
packet marginals $x$, $l(x)\le b$. Fix $b,H,K,D,A\ge1$,
$0<\epsilon,\eta\le1/4$. Under the thresholds below fix a
\emph{translation} packet $P_*$ before learning the old law
or requested gains. Suppose a finite random history specifies $O$
with $l(I(O))\le H$, $\sum_L |O\cap\partial_B L|\le2K$ and
probability $\le\rho$ of differing from $B$ per block row.
Given each history, assume domination on up to five fresh
positions by $D$ times their reference product. Write $Z$
for the fresh sum. One can preserve inputs and return failure
on mass $\le\eta$ or a matching $Q$ changing only internal edges with
\[
\ang{c_j(I(Q))-c_j(I(O))-c_j(Z)-c_j(P_*)}\le\epsilon,\qquad
m z(O\triangle Q)+l(P_*)\le C b
\]
for all $j$, $C=\poly(d,D,1/\epsilon,1/\eta)$ and
$l(P_*)\le Cb$ unconditionally. Success and change per row
have probability $\le\rho/A$ given each history.

For lists from Lemmas~\ref{ch:packets} and~\ref{ch:choice}
let $n_*$ bound graph size, $q$ be the group order and $\alpha$
the energy threshold.

Put $S=100+\log(2n_*q)+k+d+D+A+b+H+K+1/\epsilon+1/\eta+1/\alpha$.
Take $\rho$ sufficiently small inverse polynomial in $S$, then
the maximum outgoing sum of $x$ sufficiently small inverse
polynomial in $S,1/\rho$. Deterministic time is $(n_*q)^{\poly(S)}$ times a
polynomial in explicit input size.
\end{lemma}
\begin{proof}
First take $I(O)=O$ and $Q$ to be cycle packets with $l_e\le1$
and old vertex loads $\le\rho$. Bound $d_l(Q,O)$ instead
of $m z(O\triangle Q)$ and count both incoming and outgoing
changes. Let $N$ bound the encoding size of the labelled graph and
numerical parameters, excluding the input laws. For graph order
$n$, call polynomial bounds
in $J=100+\log(2N)+d+k+D+A+b+H+1/\epsilon+1/\eta$ ordinary.

\paragraph{Reserving short corrections.}
Put $h=\lceil100(d+1)/\epsilon\rceil$, $L=10^{10}h^6$,
$\Delta=1/(100h)$, $e_0=1/(10^4dL)$, $\eta_0=\eta/100$,
$\delta=e_0\eta_0/(10^{10}(d+2)D)$ and $T=800dh^4/\delta$.
Choose ordinary $P_1\ge10^4A(1+2Td)$, $1/\gamma>1$ increased
below, $\theta=\rho/P_1$. For each integer vector $a$ with $\|a\|_1\le L$
maximize $\sum_C y_C|a^\top c(C)|$ over packings with load
$\le\theta$, cost $\le b$ and $\le n$ rounded units
$\lfloor2nl_e/\gamma\rfloor$ per cycle. Layer by steps and units
as in Lemma~\ref{tiny-insertion-th:main}, recording a sign,
actual cost and visits. Splitting walks and rechoosing signs
only improves value. This yields polynomial support, testing
all cycles of length $\le\gamma/2$ and using only lengths
$\le\gamma$.

Call $a$ narrow at optimum $\le\delta$. Otherwise one sign
gives subpacking label $v_a$ with $|a^\top v_a|\ge\delta/2$.
In a maximum absolute determinant basis $v_i$ from these vectors
all coefficients of each $v_a$ have magnitude $\le1$ by column
replacement. Thus $W=\{\sum_i t_iv_i:|t_i|\le T\}$ satisfies
$s_W(a)\ge T\delta/(2d)\ge100h^4$ on nonnarrow tests.
Sum basis packings scaled by $2T$ to get $Y_*$ of cost
$\le2Tdb$, load $\le2Td\theta$. With $\mu=c(Y_*)/2$,
cycle subpackings realize $\mu+W$ (zero for empty basis).
Put $U=100(d+1)(2Tdb+1)$. Round $Y_*/2$ by
Lemma~\ref{fractional-tiny-rounding-th:round} with labels
$(c_e,l_e)/U$, lengths $(d+1)l_e/U$, accuracy $\Delta/U$.
Normalized cost and loads are below one. Shortness follows
by decreasing $\gamma$. This fixes $P_*$ with
$\|c(P_*)-\mu\|_\infty\le\Delta$, $l(P_*)\le Tdb+1$.

\paragraph{Controlling narrow tests.}
For each member $a$ of a maximum determinant basis of narrow
tests, duality gives $s_v,\lambda\ge0$ with
$\theta\sum s_v+b\lambda\le\delta$ and
$|a^\top c(C)|\le\sum_{v\in C}s_v+\lambda l(C)$ on tested
cycles. Set $f=a^\top c/L$ and
$s_e=\min(1,s_v+\lambda l_e)$ at departures from $v$.
Then $s(C)\ge|f(C)|$ for $l(C)\le\gamma/2$. With $o=\E O$
and outgoing fresh sums $\le\theta$,
$s(x)\le2\delta$ and $s(o)\le\delta(P_1+H/b)$.
Use the observation in \unitref{tiny-insertion} for
$s\mp f$ with lengths $l+s$, threshold $\gamma/2$,
$\xi=\delta/(b+1)$ and capacities $x+o$.
Off the cut the distances $p_\pm$ from an extra free source
in lengths $\ell\mp f$, $\ell=s+\xi(l+s)$, lie in $[-n,0]$.
Hence with $p=(p_+-p_-)/2$ and $h'=-(p_++p_-)/2$,
$|f+\partial p|\le\partial h'+\ell$.

Use vector $f$ with one-norm, sum heights and remainders,
unite cuts. Height is $\le dn$, remainder $\ell_0$ satisfies
$\ell_0(x)\le4d\delta$, and $\ell_0(o)$ and cut capacity
$(x+o)(F)$ are ordinary by Lemma~\ref{angular-transfer-diamcut}.

\paragraph{Combining packets.}
Open packets at $F$ with private stubs, emptying each above
$(D+1)(1+(x+o)(F))/\eta_0$ cut arcs and retaining old data.
This preserves domination with loss $\le\eta_0$ by Markov.
Apply Lemma~\ref{layer-changes-th:main} with ratio $16A$,
accuracy $e_0$, failure $\eta_0$, price $a=\xi l$, resource
$dl+a$, remainder $\ell_0+a$. Open count and expected resources
are ordinary, expected fresh remainder
$\le(4d+2)D\delta\le e_0\eta_0/10^6$. Restore cuts. New cut
decisions require fresh visits, of conditional probability
$\le D x(\delta^+v)$, giving combined change bound $\rho/(4A)$
at sufficiently small loads.

Discard truncations and $l(Z)>Db/\eta_0$, the latter costing
$\le\eta_0$. The result $P$ satisfies
$\|f(P)-f(O)-f(Z)\|_1+d_a(P,O+Z)\le e_0$.
Thus $d_l(P,O)\le H_1=Db/\eta_0+e_0/\xi$ and by column
replacement $|a'^\top(c(P)-c(O)-c(Z))|\le dLe_0$ for every
narrow test. Given success vertex loads are
$\le(\rho+\rho/(4A))/(1-3\eta_0)\le2\rho$.

\paragraph{Inserting the correction.}
By Lemma~\ref{zonotope-bands-lem:cover} for $W$ and
$c(O)+c(Z)-c(P)$ there is $Y\le Y_*$ in cycle coordinates
with $\dd{c_j(Y)-\mu_j-c_j(O)-c_j(Z)+c_j(P)}\le\Delta$.
Enumerate integer translates within $(k+2)n+Tdb+1$ per
coordinate and solve linear programs in the basis coefficients.
Apply Lemma~\ref{shadow-cells-th:main} at $P$ with $z_P=z$, lengths
$(d+1)l/U$, old bound $H+H_1$, labels
$(c_e,(1-2P_e)l_e)/U$, accuracy $\Delta/U$, failure $\eta_0$
and change bound $\kappa=\rho/(4A)$. Old load is $\le8A\kappa$.
The supply meets all bounds by increasing $P_1,1/\gamma$
before choosing $\rho$, since $H_1$ is independent of them.
The last coordinate measures movement, giving
$\|c(Q)-c(P)-c(Y)\|_\infty\le\Delta$ and
$d_l(Q,O)+l(P_*)\le H_1+3Tdb+2
\le b(D/\eta_0+2e_0/\delta+3Td+2)$.
Errors sum to $\le3\Delta$. Both directions cost $\le2\kappa$
given intermediate history since changing a column changes its
holder. This proves the conditional bound with failure
$\le4\eta_0$. Enumerating bases of size $\le d$ among
$\le(2L+1)^d$ tests and running these subroutines takes
$N^{\poly(J,1/\rho)}$ times a polynomial in explicit input size.

\paragraph{Returning to matchings.}
Halve error and failure allowances. Center labels modulo one
and round toward zero on dyadic mesh
$\nu\le\epsilon/(10n_*(k+4))$, rounding lengths up with budgets
$b+1,H+1$. Label error is $\le(k+3)n_*\nu$.
In each block add artificial arcs on all ordered pairs including
loops with zero label, length $M>2C(b+1)+1$ using the packet
coefficient. Close each excursion of $O$ relative to $B$ outside
a block by such an arc between its endpoints. This uses $\le K$
arcs preserving loads. With old budget $H+1+KM$, cap lengths
above this budget plus $M$ and subdivide into private chains of
step length $\le1$. Artificial and capped arcs cannot be edited
or enter the translation. Restore exterior and crossing edges
once, preserving occupied ports. A physical change pays for
any changed reference edge in its row. Absorb $b+1\le2b$ into $C$.

\paragraph{Dependence on the history.}
Only marginal calculations, cuts and rerouting use the explicit
laws, all in polynomial time. Rounding uses graph data, parameters
and, for the correction, $P,O,Z$ and the reserve. Basic solutions
of polynomial-size programs suffice for the $\le d$ basis packings
and coefficients. With dyadic tolerances and the mesh and cap above,
$\log N$ is polynomial in $S,1+\log(2/\rho)$ independently of
earlier histories. A fixed power of $S$ for $1/\rho$ suffices.

Lemma~\ref{ch:packets} mixes at most $h$ requests, each averaging
$O(k^2)$ disjoint copies in our applications. Each copy is uniform
on a polynomial list. Thus support and common denominator bit
length are polynomial in $n_*,h,k$. Conditioning $k$ draws
only discards tuples and renormalizes. Lemma~\ref{ch:choice}
gives $D=64$ for one list and $64^2$ for two independent lists.
\end{proof}

\section{Recovering exchanges after a change of matching}\label{sec:recovery}
We compare two outcomes of the change of matching. A path that occurs
often in one cannot repeatedly connect sets far apart in the residual
metric of the other. A loss of angular value would force many such
connections.

\proofunit{portal-protection}{Ordered partitions and heights}
\paragraph{Separation.}
Let $d$ be directed distance for lengths $L\ge0$ on $N\ge2$
vertices, $b=1+\lceil\log_2 N\rceil$, $r=10^{-3}$.
Write $I(S)$ for the interval spanned by the ranks of $S$,
and $I<J$ for $\max I<\min J$.

\begin{lemma}\label{portal-protection-le:partition}
For $0<\delta\le r/(100b)$ there are random ordered ranks
of two-way diameter $\le r$. Arc $e$ rises with probability
$O(b^2)L_e$. Each set in a fixed list is exceptional with
probability $O(b^2)\delta$. For nonexceptional $S,T$ with
$I(S)<I(T)$ the minimum distance $d(S,T)$ exceeds $\delta$.
\end{lemma}
\begin{proof}
For $d(u,v)>r$ in a cell, the global radius-$r/3$ out-ball at
$u$ and in-ball at $v$ are disjoint. Take one meeting at most
half the cell. Split off its intersection at radius $x$ as first
child for out-balls, last for in-balls. Recurse. For exponential
$x$ of rate $\lambda=100b/r$ conditioned on $x\le r/3$, integration gives
$\Pr[|x-a|\le s]\le O(\lambda s)(\Pr[x\ge a]+N^{-10})$
when $s\le1/\lambda$.

For out-balls a rise requires $x$ within $L_e$ of tail distance.
Reaching that distance captures the tail in the small child, at most
$b$ times. Sum conditional probabilities over $<N$ splits.
Similarly flag sets within $\delta$ of the boundary at their maximum
distance here if none lies farther right outside, or minimum if none
lies farther left. Reaching these distances captures their rightmost
or leftmost point respectively. When separating $s\in S,t\in T$
with $I(S)<I(T)$, all present $S$ go left or all present $T$
right. Thus $d(s,t)\le\delta$ triggers one flag.
Reverse arcs and order for in-balls.
\end{proof}

\paragraph{Marking exchanges by cuts.}
Contract the current pairs. For a circuit $C$ whose two halves
are nonincreasing in rank forward, take $d_C$ at most its angle.
Mark reversed edges of the first half with expected count
$w_C=(d_C-32L(C))_+$. Make ranks the leaves of a balanced binary
tree and assign $C$ to the smallest node spanning $I_C$. At an
internal node both halves cross the cut between children by
connectivity, equal endpoint sets and monotonicity. Mark one
reversed crossing with probability $w_C$.

Within each leaf use Lemma~\ref{phase-height} and split at an
independent uniform height in $[0,1/10]$, larger heights first.
Summing \eqref{portal-protection-eq:potential} counts the same
height difference twice. Thus distribute $w_C$ over reversed edges
with positive height drop $\Delta$, at most $2\Delta$ per edge.
Each crosses upward with probability $10\Delta$. On crossing,
mark with probability its share divided by $10\Delta$. A reversed
edge newly decreasing in rank has height increase $\le32L_e$,
so this occurs with probability $\le320L_e$.

All marks at a node cross its cut upward. Distinct nodes at the
same depth have separated intervals. Use independent coins given
the thresholds, so counts for disjoint original intervals are
independent.

\proofunit{portal-sampling}{Angular transfer}
A linkage $O$ on $N$ positions consists of disjoint cycles and
$k(O)$ open paths with private forced stubs. Unused positions
carry free zero-gain dummies. Let $z\ge0$ price the physical arcs.

\begin{lemma}\label{portal-sampling-cor:log}
Let $M\ge1$, $0<\alpha,\eta\le1/2$,
$H\ge10^6+\log_2(2N)+h+M+1/\alpha+1/\eta$, $t\ge H^{100}$.
Suppose $z(O)\le Mt$, $k(O)\le t/H^{90}$ and
$\Pr[v\in O]\le(Ht)^{-1000}$ for each position.
Fix a fractional cycle packing $y$ of vertex loads at most one
and price $\le Mt$.
Except with probability $\eta$, every $\chi$ with
$U_\chi=\sum_C y_Ca_\chi(C)\ge\alpha t$,
$a_\chi(C)=\ang{\chi(g(C))}$, admits a fractional exchange
packing at $O$ of unit loads, angular value $\ge t/(2H^{150})$
and cost $\le Mt$ counting both halves, fixing all stubs.
For disjoint packets take unit weights on their cycles and use
subadditivity of angles.
\end{lemma}
\begin{proof}
Greedily select dissociated passing tests by increasing $U_\chi$.
For the resulting list $J$ put $\mu_C=(t/h)\sum_{\psi\in J}y_Ca_\psi(C)/U_\psi$.
Thus $\sum\mu_C\le t$, $\mu_C\le y_C/\alpha$. Each passing $\chi$
is a signed sum of selections no later, giving
$\mu_C\ge ty_Ca_\chi(C)/(hU_\chi)$ and
$\sum\min(\mu_C,y_Ca_\chi(C))\ge\alpha t/h$.

Fix a failing $\chi$. If column $v$ holds edge $E_v$ from row
$j(v)$, contract $uv$ to $u\to j(v)$ with gain $g(uv)-g(E_v)$,
omitting forced pairs. Packing duality gives prices $\ell_i\ge0$
of sum $\le t/H^{150}$ and cost multiplier $\le\beta=H^{-150}$.
Thus $L_{uv}=\beta z_{uv}+b_v$, $b_v=\ell_{j(v)}+\beta z(E_v)$,
cover closed-walk angles by splitting, $\sum b_v\le(1+M)t/H^{150}$.

\paragraph{Rare connections.}
Set $\delta=H^{-40}$, $D=H^{20}$. For cycles $C,E$ avoiding open
ends with $L$-distance $d(V(C),V(E))>\delta$, an independent
linkage contains a segment from $C$ to $E$ of cost $\le D$ with
probability below $(Ht)^{-70}$. Otherwise conditioning on existence
gives a simple segment of position probabilities $\le(Ht)^{-930}$.
For $f=\min(1,d(V(C),\cdot))$, zero on omitted rows, away from ends
$f(v)-f(u)\le\beta z_{uv}+b_v+(f(v)-f(j(v)))_+$.
The last terms sum to $\le\sum b_v+2k(O)$ by telescoping along $O$,
since dummy lengths $b_v$ cover decreases away from ends.
Paying one per arc meeting ends gives expected rise
$\le\beta D+(Ht)^{-930}(2\sum b_v+6k(O))<\delta$, impossible.

\paragraph{Counting.}
Discard cycles meeting ends. Remaining circuits against dummies
cost $L(C)=\sum_{uv\in C}(L_{uv}+b_v)$, hence
$\sum y_C L(C)\le(2+3M)t/H^{150}$.
Apply Lemma~\ref{portal-protection-le:partition} after contraction.
Discard exceptions and circuits with forward rises. We can lose
$\le t/H^6$ in $\mu$ with $\le t/H^{100}$ rising dummies since
expectations are bounded by $2k(O)/\alpha+O(H^2)(\delta t+\sum y_C L(C)/\alpha)$
and $O(H^2)\sum b_v$ respectively.

Mark reversed dummies $j(v)\to v$ with
$d_C=\min(\mu_C/y_C,a_\chi(C))$, weighting marks by $y_C$.
Expected weight is $\ge\alpha t/(2h)$. Attach marks to their
heads in $O$. Unused positions contract to loops. Break at ends
and refined rank decreases, omitting those visits. Intact cycles
have no marks. Whenever a step would exceed cost $D$, charge it
to the current strand and start the next at its head. Thus segments
between marks cost $\le D$ and the expected strand count is
$\le3k(O)+2(t/H^{100}+320\sum b_v)+Mt/D\le t/H^{18}$.

Per strand and tree depth let $m_i$ be mark weights by node.
Each $m_i\le1$ by unit loads since the strand crosses each cut
at most once. Thus $\sum m_i\le2+2\sum_{i<j}m_i m_j$ by squaring.
Each product uses separated intervals and a witnessing segment,
so only rare pairs contribute. For fixed $O$ and original ranks
each such pair contributes in expectation at most $\mu_C\mu_E$
over all strands by independence of its two mark counts.
Averaging over $O$, with zero marks off failure, gives
$\Pr[\mathrm{failure}]\alpha t/(2h)\le2Ht/H^{18}+2t^2(Ht)^{-70}$.
\end{proof}

\section{Creating exchanges by changing the matching}\label{sec:activations}
\proofunit{decorated-transfer}{Pairs of paths on a directed cycle}
An \emph{activation} is a cycle with choices between paths of
common ends, separated cyclically by ordinary arcs. Each resolution
is simple. Support includes both branches. For phases $\theta$
modulo one sum the angles of branch differences as reward.
After installing a resolution each choice gives an exchange packet.
Allow ordinary cycles earning their angle.

\begin{lemma}\label{decorated-transfer-thm:main}
For a circulation $x$ on $n$ vertices let
$L=\min_p\sum_{uv}x_{uv}\ang{\theta_{uv}+p_u-p_v}$.
Given $0<V\le L$, we can pack these objects fractionally under
support capacities $x$ with reward $\ge V/(C\log^3(2n))$ for
absolute $C$. Time is polynomial in input length and common phase
denominator.
\end{lemma}
\begin{proof}
Test dual prices $z\ge0$ of cost $Y=x(z)$. Check closed-walk
angles by shortest paths tracking residues and split violations.
Lemma~\ref{angular-transfer-diamcut} at $r=10^{-3}$ deletes arcs
$F$ of mass $O(H^2Y)$, $H=2+\lceil\log_2(2n)\rceil$.

Give ordinary steps weight $-10^4z_e-10\ind_F(e)$ and pairs of
walks off $F$ with common ends their reward less $10^4$ times
combined price. Shortest walks per residue suffice. Consider a
positive closed walk of price $B$ visiting $F$ $k$ times.
Inside each remaining strong component the proof of
Lemma~\ref{phase-height} bounds centered sums on a walk $W$ by
$5r+10z(W)$. Hence $k>0$, else extreme resolutions
differ by at least total reward and at most $40B$ using also the
short-cycle bound.

Cut at $F$. Components occur in acyclic order per run.
Color internal choices alike and external ones alternately in
two further colors. Keep one color and fix the rest.
For internal choices split blocks at component crossings.
Separate successive retained external choices at a crossing
of the intervening fixed choice. Replace each block by its
two resolutions externally or its two real extremes internally.
At internal price $\le r$ their angular difference covers all rewards,
otherwise loss is at most 50 times price by the real bound.
Erasing loops on both paths loses $\le2B$ by closed-walk angles.
Every resolution is now simple per run.

At any cyclic repetition fix the at most two incident choices and
split there. Both pieces contain deleted arcs. At the join only
fixed portions in the join component can repeat within a run.
Erase these loops, preserving separators. Testing branch pairs
detects repetitions, with $\le k-1$ splits. Unless some activation
violates its price, this color earned $\le52B+2k+2B$ since final
supports cost $\le2B$. Summing over colors contradicts positivity.

Without positive closed walks, longest weights $f$ from a free source
increase by at
least each step weight. Balance gives
$\sum x_{uv}|f(v)-f(u)|=O(H^2Y)$. Partition heights at mesh
$b=1/100$ with uniform shift. Exclude $F$ and arcs crossing
intervals, of expected mass $O(H^2Y)$.
Draw $s$ uniformly in $[a,2a]$, $a=b/(4\cdot10^4)$.
Among ancestors $A_v(s)$ in $v$'s interval reaching $v$ off
$F$ at price $\le s$, use the first in one random permutation.
Its eligible path phases span a shortest arc of width $W_v\le2b$ by
the pair inequality. Call its left endpoint $p_v$.

For remaining $e=uv$ put $U=A_u(s)$, $D=A_v(s)$,
$U'=A_u(s-z_e)\subseteq U\cap D$.
The first in $U\cup D$ misses nonempty $U'$ with probability
$\le\log(|U\cup D|/|U'|)\le\log(|D|/|U|)+2\log(|U|/|U'|)$.
The first term cancels by balance up to $\log n$ per excluded
arc. The last averages $O(Hz_e/a)$ by integration, replacing
empty sizes by one and charging the case $s<z_e$ separately.
Thus total expected exceptions cost $O(H^3Y)$ in mass.

On success the ancestor's phase arc of width $W'$ at $u$ for
radius $s-z_e$ lies in the old arc and translates inside the arc
at $v$. Thus $\ang{\theta_e+p_u-p_v}\le W_v-W_u+2(W_u-W')$.
The $j$th nearest ancestor has selection probability $\le1/j$,
and its width increases monotonically to at most $2b$, giving
integrated increment $\le2bz_e$. Summing harmonically and using
balance gives $V\le O(H^3Y)$. Thus $Y\le V/(CH^3)$ forces a
violation for large $C$. As in \unitref{fractional-marginals}, the ellipsoid
run gives a polynomial infeasible subsystem (prices cap at $2n$,
rewards have common denominator). Apply duality.
\end{proof}

\proofunit{jump-activation}{Closing a chain}
A path with $k$ separated choices of reward $\ge1/8$, simple
in every resolution, and a simple return yield disjoint activations
keeping $\ge k/6-1-80B$ choices. Here $B$ charges path (both branches)
and return at lengths paying closed-walk angles.

Label each choice and following gap by its index, initial gap by
one. Return contacts go from $k$ to one. On consecutive contacts
dropping from $j$ to $i\le j-4$, close along compatible branches
keeping intermediate choices. In the union $U$ of intervals $[i,j]$,
disjoint intervals chosen longest first cover $\ge |U|/3$ labels
by threefold dilation, retaining $\ge |U|/6$ choices disjointly.
For $1<h<k$ outside $U$ take the first contact below $h$ and last
preceding one above $h$. Both labels are within three of $h$,
intervening labels equal $h$. Comparing closures through either
branch forces cost $\ge1/16$. Each arc pays at most seven times by
its label or preceding contact label. Thus $k-|U|-2\le112B$.

\proofunit{giant-activation}{A supply inside a block}
Use $X=x+P$ for fractional assignment $x$, matching $P$ and current
matching $O$. Let $H\ge10^5+\lceil\log_2(2N|G|)\rceil$ where $N$
bounds graph size. Controlled constants $C$ vary polynomially in $H$.
Take $L\subseteq I$, weights $b$ dominating row costs of $X$ in price
$w$, $1/H\le b(I)\le H+1$, $w(X+O)\le H$. For $r=V/t$ assume
$X(\partial_O L)\le Hr$ and $\beta\otimes\beta$ routes at $O$
under $HX/r$, where $\beta=b|_I/b(I)$. Require undirected
variation $\ge V/H$ under $x$ on $L,O(L)$ with phase lifts bounded
by $HVw$ modulo potentials. Subtract $O$ at each tail internally,
put zero phase elsewhere and write $W$ for internal directed
angular optimum under $X$.

\begin{lemma}\label{giant-activation-le:supply}
If $t\ge C$, $w(P\triangle O)\le1/C$ and $W<V/C$, we can list
activations $D$ with weights $p_D$, supports $S_D$ and $1\le s_D\le t$
internal choices of reward $\ge1/8$, with $\sum p_Ds_D\ge V/C$
and $\sum_{D:e\in S_D}p_D\le CX_e$.
\end{lemma}
\begin{proof}
The global directed optimum costs $\le W+Hr$ by crossings.
Let $\ell$ be its dual. Balance internal $x$ by artificial arcs
of mass $\le Hr$ and zero phase. Circuit cancellation certifies
the potential bound $V/H$ in Lemma~\ref{decorated-transfer-thm:main},
giving reward $V/C$.

Orient differences into $[0,1/2]$. Group choices until reaching
$1/8$, including intervening arcs in both branches. Group sums
are below $5/8$. Freeze incomplete tails. Comparing the first group
(or all choices if none completes) gives some resolution of angle
$\ge\min(1,s)/16$ for reward $s$. Thus ordinary cycles and tails lose
$O(W+Hr)$ by $\ell$ or charging artificial arcs. Cutting there and
freezing touched choices costs $O(Hr)$ more and leaves open chains
of weight $O(Hr)$. Physical multiplicity is $\le2x$.

Freeze choices costing below $1/16$ at $m_e=HV(w_e+w(P(i)))$
in row $i$. By cancellation each consumes $\ge1/16$ of the
remaining $HV|w(O(i))-w(P(i))|$ on its branches.
Thus loss is $\le32HVw(O\triangle P)$, leaving weighted
size $V/C_1$ for sufficiently strong hypotheses.

Take $q=\lfloor t/J\rfloor$ for controlled $J$ large compared with
$HC_1$. Cut open chains every $6q$ choices losing $O(qHr)$ at ends.
Keep shorter cycles intact, splitting longer ones into pieces
of $6q$ to $12q$. Per cut piece sample uniform slots in the first
and last $q$, then branch arcs there proportionally to $m$, fixing
those branches. Between their tails remain $\ge4q$ choices.
Each endpoint measure at $i$ is $\le64HVb(i)/q\le Cr\beta(i)$ by
multiplicity. Close via an independent point of law $\beta$, using
$\le Cr$ times product demand and erasing return loops.

Weighted size is now $\ge V/C_2$, loads $\le C_2 X$.
Each object pays $\ge1/16$ in $\ell$ by comparing one choice.
Applying \unitref{jump-activation} to returned pieces leaves size
$\ge V/(6C_2)-O(C_2)(W+Hr)$, sufficient by choosing $t,V/W$
large last. Finite endpoint choices and flow decompositions suffice.
\end{proof}

For disjoint interiors $L_I$ let $V_I=tr_I$, $R_0=\sum r_I\ge s$,
$W_I<r_I$. Allow missing product demand of $r_I$-weighted mass
$\epsilon R_0$ with loads $\le CX/r_I$ individually and
$\le C(R_0/s)X$ in weighted sum. Failed legs lose $\le C_3t\epsilon R_0$
choices by the endpoint bound alone. Choose $\epsilon$ small first,
then $t$ large compared with flow constants. Summing gives size
$\ge tR_0/C$, weight $\le CR_0$, loads $\le CX$ per cell
and $\le C(R_0/s)X$ overall. Keep activations per piece together.
Removing objects below $t_0$ choices leaves weight $\ge R_0/C$
for $t\ge C'(t_0+1)$.

\section{Combining activations}\label{sec:joint}
The preceding construction gives choices at several different
matchings. We now need them at one matching. The main step is to
bound how much angular value can be lost when resolving conflicts.

\proofunit{oversupply}{The required packing}
Keep the setting of \unitref{giant-activation}, taking $N\ge V$.
Let $\psi$ be the tested character, $Y$ the incidence sum of both halves
of a packing $y$, and $F_\psi(y)$ its angular value.

\begin{lemma}\label{oversupply-main}
For integer $t'\ge t$ set $s=V/t'$ and take $u\ge0$ with $u(X+O)\le1$.
If $t\ge C$, $V\ge(Ht')^a$ and $w(P\triangle O)\le1/C$, for
controlled $C$ and absolute $a$, either $W\ge V/C$ or we can
construct a law of matchings $A$ with unit-load fractional exchange
packings $y$ there on $L,O(L)$ satisfying
\begin{align*}
(w+u)(A\triangle O)+(w+u)(Y)&\le C/s,&
|A\cap\partial_O L|&\le Cr/s,\\
\E[\ind_{A\triangle O}+Y]&\le(C/s)(X+O),&
F_\psi(y)&\ge t'/C .
\end{align*}
Time is $(N|G|)^{\poly(H,t')}$ times a polynomial in input bit lengths.
\end{lemma}

We use the minimax argument of \unitref{fractional-marginals} twice.

\paragraph{Choosing owners.}
For $W<V/C$ use Lemma~\ref{giant-activation-le:supply} with its
modified gains. Work on $X+O$ support. Given $v\ge0$ off $B=O$,
$X(v)\le1$, put $p=w+u+v+\ind_{\partial_O L}/r$.
Charge $c(e)=V(p_e+p(B(i)))$ off baseline in row $i$, zero on $B$.
Then $c(X)\le C_1 V$ and $c$ covers movement and exchange costs
at $Vp$ by pairing rows.

With list constant $C_0$ discard $c(S_D)>2C_0^2C_1s_D$, losing
at most half the weighted size by summation. A dyadic class
$b\le s_D<2b$ has weight $\ge V/(4C_0Hb)$, hence normalized
row loads $\le8C_0^2 Hb/V$. Choose $m$ entries successively
minimizing $\sum_v2^{n_v}$ for current row counts. For any required
$m=\poly(Ht')$ take $V$ so large the load bound is $\le1/m$.
The sum grows by factor $\le1+1/m$, giving $n_v\le2H$.

Draw $k=\lceil t'/b\rceil$ independent uniform entries (owners).
Owner $i$ installs a resolution $P_i$. Split each toggle into
exchanges $C$ there, assigning masses $d_C$ totaling $1/8$ per
toggle, each bounded by its angle by subadditivity. They are disjoint
within owners. Baseline positions (paired rows and columns) in
support $U_i$ include exchange vertices $S_C$. Two extreme resolutions
(all first or all second) cover $U_i$ by cycles, physical edges forward,
baseline backward. Split at unit cost, keeping expensive arc endpoints
as singletons. For controlled $h\ge H$, $T=ht'$ there are $\le T^3$
paths per cover, $t'/8\le\sum d_C\le t'/2$ and
$\sum_i c(P_i)+\sum_C c(C)\le T$. Position probabilities per owner
are $\le\rho=2h/m$, arbitrarily small inverse polynomial in $T$.
Seek $Q$ costing $\le T+1$ with unit-load packing costing $\le t'$
of modified value $\ge t'/h^{150}$. For $k=1$ take $P_1$ and all
scored exchanges at weight $1/h$.

\proofunit{laminar-edits}{Controlling changes on nested sets}
On contracted positions let $Z$ sum the owners' nonbaseline arcs
and $x_*=\E Z$. Partition recursively to polynomial depth in $T$.
Each node deletes arcs so remaining interchild arcs go forward
in some order. Recurse on remaining internal graphs.
Assume each node before and after deletion has $\le K=\poly(T)$
expected open pieces of input cycles, including isolated visits.
For common $z\ge0$ and deletion prices $p_i\ge0$ depending only on
owner $i$, all vanishing on arcs available at leaves, suppose
$\E\sum_i(c+z+p_i)(P_i\setminus B)\le B_*=\poly(T)$.
For inverse polynomials $\epsilon,\eta$ in $T$, except on mass
$\eta$, some matching $Q$ satisfies on nonbaseline arcs
\[
(c(Q)-c(Z))_+ + \sum_e z_e|Q_e-Z_e|
+\sum_i p_i(P_i\setminus Q)\le\epsilon .
\]

\begin{proof}
Separate deletions on private wires leaving terminal stubs, then
bisect ordered children including an outgoing event after each
for arcs to later children. Extend these through intervening events
on private wires priced once, likewise terminals to outer boundaries.
Prescribe input uses of cut wires so arbitrary pairings concatenate.
Check bypass wires for repetitions before stripping them.
Load and piece bounds persist since each piece visits an interval
once at most, intact cycles stay within one child, and removed uses
number at most the resulting pieces. Depth $J$ and log node count
$\log M$ stay polynomial in $T$. Resources $c+z+p_i$ add, errors
are subadditive.

Truncate inputs independently to empty above resource $10B_*/\eta$,
losing $\le\eta/10$. Round node resources up to dyadics $Y_i$ with
dyadic floor just above $1/M$. For $Y=\sum Y_i$ we have
$\sum_{\rm nodes}\E Y\le C=2(J+1)B_*+2k$ and $A=\poly(T)$ bins.
Use the \hyperref[routing:prune]{stopping rule} of
\unitref{layer-changes} with no old input or change price.
Set $\theta=\epsilon\eta/(10^4 C)$, $\tau=\theta/(100(k+1))$,
$p_0=\theta\tau/(100(k+1)A)$ for every bin and
$\xi=\theta p_0/100$. Local tests must fail with probability
$\le\xi$ even after conditioning one input on any nonrare parent
bin. Independence persists, the expected piece count is $\le K/p_0$
and loads are $\le\rho/p_0$. Reject counts above $2(K+1)/(p_0\xi)$,
costing $\le\xi/2$. Use Lemma~\ref{layer-free-th:main} at all
dyadic scales with total remaining failure $\le\xi/2$, emptying
individual inputs above each tested scale or count.

For the general test take all open lists fresh at price
$(c+z)/\max_iY_i$ and tolerance $\theta/20$. This gives error
$\le3Y$, improved to $\theta Y$ at leaves since only $c$ remains.
Successful wires have zero error. At dominance use the dominant
$a$ as old with prices $(c+z)/Y_a,(z+p_a)/Y_a$ and the same
tolerance. Added cost is $\le\sum_{i\ne a}Y_i+\theta Y_a/20$,
lost price $\le\theta Y_a/20$, giving error $\le\theta Y$ even
charging all others. The stopping estimate gives expected error
$\le11\theta C$ outside root failure, including leaves. Apply Markov.
\end{proof}

\proofunit{adaptive-diameter}{A common matching}
Call a tuple regular when at most $h$ supports contain each
position, with exception probability $\le N(k\rho)^h<h^{-3}$.
Form balanced $\Gamma$ with $h+1$ copies of $Q$ forward and
$Z'=(h+1)B+\sum_i(P_i-B)$ backward. Cancel opposite copies
of identical edges. Each permutation $O_i$ of $Q$ forward and
$P_i$ backward, omitting agreements, still embeds separately.

Put $\beta=h^{-150}$, $\epsilon=T^{-2000}$. A test $f$ on
bipartite vertices takes values in $[0,1]$, with position tolls
$g\ge0$, $\sum g\le10T$, satisfying
$f(v)-f(u)\le\beta c(uv)+g_v$ from rows to columns and
$|f(u)-f(B(u))|\le g_u$. For paths $W:u\to v$ put
$b_f(W)=(f(v)-f(u)-\beta c(W))_+$.
Fix a rule giving subprobabilities $\nu_0,\nu_i$ on simple paths
of $\Gamma,O_i$ given tuple and $Q$, zero on irregularity or failure.
We construct $Q$ of cost $\le T+1$, failing on mass $\le T^{-20}$,
with $\E\sum_{i=0}^k\int b_{f_i}\,d\nu_i\le\epsilon$ for every
fixed $f_0$ and tests $f_i$ depending on owner $i$ alone.

Query prices in common and privately per owner and possible draw.
Besides tolls allow nonnegative reversal prices on nonbaseline
owner edges totaling $\le31T$ per applicable $P_i$. These admit
$(f(u)-f(v))_+$ since forward rises total $\le11T$ and net rise
equals that on $B$, at least $-10T$. For total tolls $G$ set
$c^*(uv)=c(uv)+G_u+G_v$ on contracted arcs.
Then $x_*(c^*)\le T+20k\rho(1+km)T=\poly(T)$ independently of $m$.

Build the preceding tree with total leaf diameter $\le\tau
=\epsilon/(10^5(k+1))$ in $c^*$. For each node $U$ set
$a_U=|U|/N+x_*(c^*|_U)$ on available arcs.
Apply Lemma~\ref{angular-transfer-diamcut} at radius
$\sigma a_U$, $\sigma=\tau/(2+2x_*(c^*))$, capacities $x_*$.
Use surviving strong components as children, stopping at each
$V$ with $2a_V\ge a_U$, diameter $\le2\sigma a_V$. Cut singleton
loops. This gives the claimed sum and depth $O(\log N+\log T)$.
Each cut adds $O(\log^2(2N)/\sigma+k)$ expected pieces, since
paths then visit each child at most once.

On arcs unavailable at leaves put $z=G_u+G_v$ plus common
reversal price and $p_i$ the private reversal price, zero elsewhere.
Per tuple minimize $c(Q)$ plus $4(T+1)/\tau$ times the edit and
deletion sums of \unitref{laminar-edits}, by unit vertex capacity
minimum-cost circulation (binary arc indicators make this linear).
Reject above $T+1$. Expected resources are polynomial by the
price bounds, so that result at accuracy $\tau/(20(T+1))$ gives
the failure bound. Accepted edit and deletion sums are $\le\tau$.

On each nontrivial path jump to the last visit to its first leaf,
retain the next transition and repeat. Price jumps along fixed
shortest internal $c^*$-paths at $c(uv)+2g_u+2g_v$ per step,
same-position jumps at $g_v$, retained forward steps at head toll,
reversals at reversal price. These dominate $b_f$ by telescoping
via baseline steps for any subsequent common or private prices.

Currently $G_v$ never exceeds nonsingleton leaf diameter. Jumps
and arrivals there cost $\le3\tau$ since leaves occur once.
Retained reversals cost $\le\tau$ as deleted arcs. Singleton tolls
count at most twice, costing $\le2\tau$ on edits. Other visited
singletons require input use, on $O_i$ by another owner since
otherwise $Q,P_i$ agree. Independence gives expected toll
$\le20k\rho T$ per index. Integrating gives an affine reply
$\le(k+1)(6\tau+20k\rho T)<\epsilon$. Mix by rational minimax.
Enumerating tuples and paths below uses only fixed costs and
weights of bit lengths independent of queries.

\proofunit{long-owners}{Witnesses for lost exchanges}
Set $D=h^{20}$, $\delta=h^{-40}$, $a=T^{-70}$.
On regular success a witness from $S_C$ to $S_E$ costs $\le D$,
following $O_i$ for one owner. For distinct owners $i,j$ it follows
$O_i,\Gamma,O_j$, joining at $p,q$ on specified cover paths of
owners outside $\{i,j\}$, possibly the same. Enumerate joins for a
canonical shortest witness per specification with simple, possibly
empty legs. Give each leg mass $d_Cd_E/T^{15}$ in its measure
of \unitref{adaptive-diameter}. These are subprobabilities since
$\sum d_C\le T$ with $\le T^{12}$ specifications including indices.

Let $B_i$ maximize the conditional mean of $\int b_f\,d\nu_i$
given owner $i$. Then $\sum\E B_i\le\epsilon$ by separate choices.
Thus all $B_i\le T^{-1200}$ except on mass $T^{-500}$.

\paragraph{Comparing independent trials.}
One-owner pairs are good at conditional witness probability $\ge a$.
For two owners let $A,R$ denote their draws with entries sampled
at $d_C/T$ (padding by null), $Y$ intervening draws. Fix $A,R$,
draw $Y$ afresh, then run three independent trials given $Y$,
retaining respectively $A$, neither endpoint, and $R$, redrawing
all else. Good pairs have some specification yielding three witnesses
with $p_1\le p_2,q_2\le q_3$ in cover order with probability $\ge a^6$.

Witnessing a nongood pair costs $\le10a$ probability per specification.
Condition on $Y$ and denote witnessing by $W$. Let $b_A$ be first
with $\Pr[W,p\le b_A\mid A]\ge a$, $d_R$ last with
$\Pr[W,q\ge d_R\mid R]\ge a$, defaulting to $+\infty,-\infty$.
Except on mass $2a$, $W$ implies $p\ge b_A,q\le d_R$.
Set $F(b,d)=\Pr[W,p\ge b,q\le d]$. Bin $A$ by increasing $b_A$
in masses $a$, splitting atoms. For bin minimum $b$ take largest
$d$ with $F(b,d)<a^3$. Where $F(b_A,d_R)<a^3$, cases $d_R\le d$
cost $\le a^3$ per bin. Larger $d_R$ lie in $(d,d_{\rm next}]$
(finally up to $+\infty$), costing $\le a$ altogether by independence.
Where $F\ge a^3$, trials succeed conditionally with probability
$\ge a^5$, hence this case has $Y$-mass $\le a$ for nongood pairs.
Mean witnessed nongood weight counting $d_Cd_E$ is thus
$\le(k+10T^{12})T^2a$. By Markov fix a regular success with weight
$\le T^{-42}$ and the stated $B_i$ bounds.

For each test $f$, good pairs with
$\min f(S_E)-\max f(S_C)\ge\delta$ weigh $\le T^{-400}$.
For one owner the bound is $2T^{15}B_i/(a\delta)$.
For two, join the first, middle and last legs of successive trials
along forward cover paths. Base allowance $\beta(3D+2)<\delta/2$,
and each join incurs at most twice its fresh support tolls,
of expectation $\le20T\rho$. Thus separated weight certified per
specification times $\delta a^6/2$ is at most
$T^{15}(B_i+\epsilon+B_j)+40T^3\rho$. Indeed retain only the event
that the charged leg occurs. Each redrawn endpoint entry contributes
denominator $T$, canceled by summing original entries, so the path
measures apply. Sum using $\rho\le T^{-1300}$.

\paragraph{From failure to marks.}
If packing fails, contract $Q$. As in \unitref{portal-sampling},
lengths $L(uv)=\ell_v+\beta(c(uv)+c(Q_v))$ off $Q$, zero on $Q$,
cover angles, where $Q_v$ is the edge at column $v$ and
$\sum\ell_v\le\beta t'$. By regularity each column occurs at most
$2h$ times in the exchanges, so $L(Z')+\sum_C L(C)\le h^7\beta t'$.
Apply Lemma~\ref{portal-protection-le:partition} to $S_C$ with
$\delta$ above. Discard exceptions and any forward rise on either
half, of expected weight $O(h^2\delta T+h^9\beta t')$. Only reversals
can decrease rank on $\Gamma$, in expectation $O(h^9\beta t')$.
Fix ranks retaining $\ge t'/10$ with $\le t'/h^{90}$ decreases.

Distance from any union of $S_C$, capped at one and constant on
$Q$ pairs, is a test. Use tolls $\ell_v+\beta c(Q_v)$ plus positive
reverse rises on $B$ summing to $\le L(B)$ by telescoping.
Give both endpoints of $I_C$ mass $d_C$. Group ranks greedily
in blocks of mass $\le T^{-60}$ except isolated heavy ranks.
At each of $O(T^{61})$ cuts, distance from entries entirely left
separates those entirely right. Missed ordered pairs have inner
endpoints together in a light block. Thus witnessed pairs
$I_C<I_E$ weigh $\le T^{-42}+O(T^{61})T^{-400}+2T^{-59}\le T^{-40}$.

Mark reversed $P_i$ edges by \unitref{portal-protection}.
Agreements with $Q$ cannot be marked. Assign marks to distinct
copies in $\Gamma$ by regularity and disjointness within owners.
The counts $M_C$ have total expectation at least $t'/11$. For every
witnessed pair with $I_C<I_E$ delete all marks on $C$ if $M_E>0$.
This costs at most $M_CM_E$ marks per pair. Since these two counts
are independent with means bounded by $d_C,d_E$, expected loss
is at most $T^{-40}$ in total.

\paragraph{Counting despite shared paths.}
Give $\Gamma$ lengths
$b_e=4c(e)/D+\ind_{\{\text{refined rank decreases}\}}$.
Their total $\Lambda$ satisfies
$\E\Lambda\le4t'/h^{15}+t'/h^{90}+320L(Z')$.
Fix a tree depth. In this paragraph only count surviving marks
at this depth. Use marked heads as sources and tails as targets.
Any path of length below one from a source to a target must
go between distinct nodes in increasing order, since it cannot
cross a cut downward. Hence it cannot witness the associated pair.

Let $p_i(x)$ maximize $(1-b(P))_+$ over walks $P$ from a source
of owner $i$ to $x$ along $O_i$, defaulting to zero. Define $a_i(x)$
likewise, following $O_i$ to some $U_j$, $j\ne i$, then arbitrary
$\Gamma$ arcs. Allow empty legs. Let $A$ be the fourth largest $a_i$
(pad by zeros), $m_i=(p_i-A)_+$. Use bars for the reverse construction
from targets with the same lengths.

The total increase of $A$ on $\Gamma$ is at most $\Lambda$ by
balance, since its decline per arc is at most $b_e$.
At most four $m_i$ are positive per vertex. Indeed at most three
$a_i>A$, and $p_i>a_i$ requires a walk avoiding all foreign supports.
Backtracking to the first support is forced by $Q,B$, so only its
unique owner qualifies. Thus the total increase of all $m_i$ on
their respective $O_i$ is at most $8\Lambda$. To see this, count
declines instead. Each is bounded by $b_{xy}+(A(y)-A(x))_+$ on
an arc $xy$ with $m_i(x)>0$, counted at most four times.

At a mark $xy$ of owner $i$ we have $p_i(x)=\bar p_i(y)=0$
by the same-owner witness prohibition. If $b_{xy}<1$, then also
$A(x)=0$ or $\bar A(y)=0$. Otherwise join a forward walk to a
backward walk across $xy$ at total cost $<3D/4$, erasing loops
separately on each of
the three legs. Among the
sixteen pairs of walks, at most four have equal endpoint owners
and at most four per side use the opposite endpoint owner as
intervening owner. Any remaining pair gives a prohibited witness,
since the source is in an earlier node and the target in a later one.

When $A(x)=0$, either $A$ or $m_i$ increases by at least $1/2$
on $xy$, since $p_i(y)=1$. The reverse case is symmetric.
Including at most $\Lambda$ marks on arcs of length at least one,
we count at most $37\Lambda$ per depth. Summing over at most $h$
depths and taking expectations gives the contradiction
$t'/11-T^{-40}\le37h\E\Lambda<t'/12$.

\paragraph{Taking the mixture.}
Enumerate $m^k$ owner tuples per response in \unitref{adaptive-diameter}.
Test accepted matchings by closed-walk flows tracking steps and
group sums, splitting into simple cycles. Some $Q$ succeeds.
Crossings cost $V/r=t$, so $Q$ has $O_H(t'/t)$ crossings and removing
crossing exchanges loses $\le t'/t$ in angle. Exterior exchanges
earn zero, internal reference subtractions cancel. Large $t$ gives
the sure bounds at $A=Q$ with $v(A)+v(Y)\le C_2/s$ for controlled $C_2$.

At fixed $A$ minimize this charge subject to the sure bounds by
the same flows on fixed support pricing both halves. Only the objective
uses $v$, so basic solutions have uniformly bounded bit lengths.
Splitting preserves charges and cannot reduce angle. Apply rational
minimax at $b=2C_2/s$ on $X(v)\le1$, $v\ge0$ off baseline.
Single-edge prices give the marginals there. Baseline changes
and exchanges charge nonbaseline edges in their row and $X$ has
degree two. Tuple enumeration, both polynomial oracle reductions
and flows take the stated time. This proves Lemma~\ref{oversupply-main}.
\hfill$\square$

\section{Choosing where to prepare exchanges}\label{sup:sec}
Return to Proposition~\ref{red:main} with $n,p\ge1$ (otherwise
use ordinary matching). Complete $y$ by unused assignments of $P$
to $Y^\sharp$. Set $\bar x=(x+Y^\sharp)/2$, $X=P+\bar x$,
$w=\omega/(100pC_0)$ and $C_w=200pC_0$. Then $X$ has degree two.
Row weights $b(v)=1/n+X(w^{\{v\}})$ sum to at most three.
Write $\beta_I=b|_I/b(I)$.

Choose $m_0\ge\max(T,C_w(1+3Kp))$ with $m_0/T$ polylogarithmic.
For $R\ge2$, $D,A\ge1$ put
\[
m_i=m_0R^i,\quad \Omega_i=\{\chi:C_wv_\chi\le m_i\},\quad
s_i=m_{i-1}/D\ (i\ge1),\quad r_0=s_1/A^2 .
\]
Then $\mathcal L\subseteq\Omega_0$ and the first $d$ with
$\Omega_d=\widehat G$ is $O(\log(2C_wN))$ since $V_\chi(x)\le n$.
Write $C$ for varying \emph{basic} bounds polynomial in
$h,\log(2N),C_w,m_0/T$ and the uniform bound on $K/T$.
By the lifts, movement of $w$-price $b$ moves tests in $\Omega_i$
by at most $m_i b$. A direct list costing order $1/s_i$ could
therefore spoil band $i-1$. We count its center one stage early,
when the bound uses $m_{i-2}$ and the cost in angle is $O(D/R)$.
The initial correction handles the first two bands.

Ryuzaki fills gaps using disjoint cycles~\cite[Sec.~2.3]{ryuShort}
and tabulates subset sums in~\cite[Sec.~3]{ryuExp}. For packet
distributions we locate variation in row sets called cells.
Their routing capacity determines when we use them.

\subsection{Product flows}\label{sup:lists}
Apply the product test of Section~\ref{red:product} to each cell
$I$ at rate $r$. Either $\beta_I\otimes\beta_I$ routes under
$CX/r$ in the full graph at $P$, or we split $I$ by a cut $S$
with $X(\partial_P S)\le2r b'$, $0<b'=\beta_I(S)\le1/2$.
Routing survives at every matching $O$ up to basic factors.
Outgoing capacity loses at most $2|P(S)\setminus O(S)|$ but
retains the corresponding $P$ edges, hence at least a third of
the old lower bound $rb'(1-b')/C$. Retest at reduced rate.

\paragraph{Simultaneous routing.}\label{unit:winner-cuts}
Suppose products of $\beta_i$ route at rates $r_i$ and that of
$\beta=\sum r_i\beta_i/R'$ at $s\le R'=\sum r_i$. For $H$
above the loss factors and $100+2\log_2(2n)+1/\epsilon$ we can omit at most
$\epsilon R'$ weighted demand and achieve loads
$r_iY_i\le H^{40}X$, $\sum r_iY_i\le H^{40}(R'/s)X$.
Otherwise the maximum throughput dual gives common and individual
prices $a,p_i$ with $X(a)\le sH^{-40}$,
$\sum X(p_i)\le R'H^{-40}$ and weighted mean distance for
$a+p_i$, capped at one, above $\epsilon$ (demand caps pay the
positive shortfall from one).

Indices of total weight $\ge\epsilon R'/4$ have distance
$>\epsilon/2$ with probability $\ge H^{-2}$. Use the separation
argument of Section~\ref{red:product}.
Subtract the value at a common $z\sim\beta$, negating and reversing
arcs if it exceeded half height. Positive parts vanish at $z$
and have $\beta_i$-mass $\ge1/(4H^2)$ both at zero and at heights
$\ge1/(4H^2)$.

Mark independently with probability $\lambda=s/R'$. Per orientation
cut where $i$ alone among marked functions exceeds $u$.
Expected integrated incoming capacity summed over all cuts is
$\le4X(a)+2\lambda\sum X(p_i)\le6sH^{-40}$. Entry requires the
winner at the head to rise through $u$ or the second largest value
to fall through it. Balance replaces integrated falls by rises,
each bounded by the largest permitted increment.

For $i$ drawn with weights $r_i/R'$ and $v\sim\beta_i$, another
marked function exceeds
$1/(16H^2)$ there with probability $\le H^{-20}$. Indeed the
mixture routes $z$ to $v$ and back at expected cost $\le4H^{-39}$
in $a+\sum_{\rm marked}p_j$, and one direction pays the rise.
Thus except for expected weight
$8R'H^{-18}$ the affected mass is $\le1/(8H^2)$ independently
of its own mark. Each remaining marked index forces incoming
capacity $\ge r_i/(32H^5)$ by its product flow throughout
$[1/(16H^2),1/(8H^2)]$. Integration gives expectation
$\ge\lambda(\epsilon R'/8)/(512H^7)$, a contradiction.

\subsection{Assigning the tests}
For $\chi\in[L_1]\Omega_i\setminus\Omega_{i-1}$ round
$C_w V_\chi(x)$ up to a power of two $V$. Then
$m_{i-1}<V\le2C_w L_1m_i$ by summing lifts and using $w(x)\le1$.
Its own lift is bounded by $Vw$.

Split failing cells from the full set at rate $r_0$. In tree order
every leaf prefix has boundary $\le2r_0\log(3n)$ at $P$.
Charge crossings to splits on the last leaf's path, using
$\min(u,1-u)\le-\log u$ for relative child mass $u$.
On either side of the median row's leaf is a flank $F$ of at most
$n/2$ rows. Apply Proposition~\ref{red:main} to $F\cup P(F)$ with
$a\ge4r_0\log(3n)$ since $x\le2X$. In an optimal packing under $x$,
circuits wholly on either flank contribute at most $\epsilon V$
each flank by the lift, and crossings at most $8r_0\log(3n)$
altogether. For small $\epsilon$ and large $DA^2$, halving the rest
gives value $\ge V/(5C_w)$ under $\bar x$ in the median leaf.

For each $V$ split that leaf further at cell rates $r_I=Vb(I)/t$.
Terminal boundaries sum to $O(V\log(3n)/t)$, since $DA^2\ge t$
and each split charges the smaller child $4V/t$ times its mass,
at most $\log_2(3n)$ times per row. Keep cells of boundary $\le Cr_I$.
A cell is useful for $\chi$ if its internal value under $\bar x$
on $I,P(I)$ is $\ge Vb(I)/C$. Useful retained mass is $\ge1/C$
for large basic $C$ then large $t$. Crossings cost at most the boundary
sum, discarded mass is $O(\log(3n)/C)$, internal value at most $Vb(I)$,
and nonuseful cells lose $\le3V/C$.

Group cells by band, $V$ and rate. Cells below $r_0$ are tiny,
those in $[r_0,s_i)$ ordinary and the rest direct. Split nontiny
ranges dyadically and also at $Ar_0,AC_*s_1$ for a later constant
$C_*$. Since $r_0\ge1$ and $V\le2C_wn$, there are only a basic
number of lists. Assign each test to one retaining useful mass
$\ge1/C$, enlarging $C$. Nondirect cells have mass $\le t/D$.
A union of tiny cells in a list of mass $\ge1/C$ routes its
product at rate $r_0$ up to basic factors, by restricting the median
leaf's flow (density ratio $\le3C$).

\subsection{Preparing and recovering a record}\label{sup:recovery}
A record on rows $L$ is a unit-load packing at a matching $Q_0$
internal to $L,Q_0(L)$. It covers tests of value at least $T'/C$
at total $w$-price $\le CT'/V'$.

\paragraph{Recovery.}
At a later date $Q$, conditional on the creation history, suppose
\begin{equation}\label{sup:rec}
V'\E d_{w^L}(Q_0,Q)\le MT',\quad
\E|Q_0(L)\triangle Q(L)|\le MT'/t,\quad
\Pr[Q(v)\ne Q_0(v)]\le(JT')^{-1000}\quad(v\in L).
\end{equation}
For $t,T'\ge J=\poly(C,M,1/\eta)$, except with probability $\eta$
all covered tests have unit-load packings at $Q$ on $L,Q(L)$
with value $\ge T'/J$ and price $\le JT'/V'$.
Indeed restrict $Q$ in $Q_0$ coordinates to $L$, using forced
stubs at crossings and omitting unchanged rows. Charge each changed
row $v$ the relative gain and length $V'(w_e+w(Q_0(v)))$ on
its outgoing arc, including stubs. Incoming stubs are free.
Apply Lemma~\ref{portal-sampling-cor:log} at $T'$ with cost factor
$C+4M/\eta$, fraction $1/C$ and failure budget $\eta/2$.
Replace the linkage by the empty one above length $4MT'/\eta$
or $T'/H^{90}$ open paths, where $H$ is that lemma's parameter.
This loses at most $\eta/2$ by Markov for large $J$.
Fixed stubs allow extension back to $Q$ and lengths dominate
actual prices times $V'$. Set $Q=Q_0$ on stopped descendants.

\paragraph{Ordinary preparation.}
A selection $L\subseteq I$ inherits $b_L=b(I), r_L=r_I,V_L=V$.
Prepare a basic number at rate $1\le a\le\min r_L$, with
$V'=V_L$, $T'=t'_L=V_Lb_L/a=t r_L/a$.
At entry $B$ take a region $E$ with $X(\partial_B E)\le a/C$
and a price $u$ with $(X+B)(u)\le C_1$ for basic $C_1$.
Require $d_{w^L}(P,B)\le b_L/C$, and for $L'=L\cap E$ require
$X(\partial_B L')\le C_1r_L$ and internal value under $\bar x$
at least $V_L b_L/C_1$ for each assigned test.

For each uncovered test apply Lemma~\ref{oversupply-main} at
the current matching with $x=\bar x$, active set $L'$, scale
$V_Lb_L$, weights $b|_I/b_L$ extended by zero, local price $w^L/b_L$
and counts $t,\lceil t'_L\rceil$. Use size bound $6C_wN$
in that lemma since $V_Lb_L\le6C_wn$. Normalize the auxiliary price
obtained by adding $w^L/b_L+\ind_{\partial_B L'}/r_L$ to $u$ for
every selection. If the directed alternative holds, divide its packing
by $2a$ and keep the matching. Otherwise exclude changes crossing
$\partial_B E$ and undo exterior changes. The loss is at most
$CX(\partial_B E)/a\le1/2$. Thus we obtain a record, paying at most
$C/a$ in augmented price and adding edge $f$ with conditional
probability $\le CX_f/a$.

By the greedy rule of Section~\ref{red:greedy}, $<h$ steps
suffice per selection. This justifies the calls inductively. Movement
$C/a$ preserves local
closeness and changes $O(Cr_L/a)$ columns per cut, each costing
two in $X$. Hence the internal witness loses only $O(C_1 r_L)$
to crossings, negligible compared with $tr_L$. Use large $t$,
then $a\ge(C\max_L t'_L)^c$ for a sufficiently large absolute $c$.

\subsection{Startup}\label{sup:startup}
Fix $\alpha=\min(1/4,\alpha_0/2)$ in Lemma~\ref{ch:choice}
and $K_0=1+64\binom l2$. We reserve $K_0$ disjoint regions per
test of rate below $Ar_0$ for permanent choices.

\paragraph{Tiny cells.}
Set $s=r_0$, $t=D_0(t_0+1)$ with $D_0$, then $t_0$ large.
Over nondirect lists post $p_*=\sum(t/V)\sum_I\ind_{\partial_P I}$.
Then $P(p_*)=0$ and $X(p_*)\le C$. Run $K_0$ passes per tiny list,
covering tests by the same greedy rule. For the current
matching $O$ and union $U$ of earlier regions maintain
\[
d_{w+p_*}(P,O)\le C_2/s,\qquad |O\cap\partial_P U|\le C_2'.
\]
Each step adds original cells of total rate $\le2s$ to the union.
Thus $b(U)\le Ct/(DA^2)$ and $X(\partial_P U)\le Cs$,
since $V\ge DA^2s$ and the number of steps is basic. The same
cut bound holds at $O$ since each changed column costs two.

For an uncovered test retain useful
cells with $L_I=I\setminus U$ satisfying
\[
|O\cap\partial_P I|+(V/t)d_{w^I}(P,O)\le C_3r_I/s,\qquad
X(\partial_P L_I)+X(\partial_O L_I)\le Cr_I
\]
and value $\ge tr_I/C$ on $L_I,O(L_I)$ under $\bar x$.
Rate $\ge V/(Ct)$ survives. The left sides of the first inequality sum to
$\le (V/t)C_2/s$, so take $C_3$ large. Uncarved cuts then cost
$O(Cr_I)$ for large $s$. Extra cuts sum to $O(Cs)$ by disjointness.
Crossing circuits lose at most the cut cost and wholly removed
ones at most $VX(w^U)\le CVt/(DA^2)$ altogether.
Use $V\ge DA^2s$ and large $D/t$. Also
$(X+O)(w^{L_I})\le Ctr_I/V$.

If cells of directed value at least $r_I$ under $X$ on $L_I$
have summed rate $\ge s$, take a subfamily of rate in $[s,2s]$.
Record their packings scaled by $t_0/s$ on the union of their
$L_I$ without moving. Otherwise weak cells have summed rate
$R'\ge V/(Ct)$. Use simultaneous routing above and the last
paragraph of \unitref{giant-activation} with $x=\bar x$, scale
$tr_I$, weights $b|_I/b(I)$ and price $w^{L_I}/b(I)$.
The first cell test gives local closeness. Normalizing gives a
support $S$ with $t_0$ choices in one selected cell, with
\[
\Pr[e\in S,\ I\text{ selected}]\le CX_e/R',
\qquad \Pr[e\in S]\le CX_e/s .
\]
Install one resolution and record the disjoint toggles on $L=L_I$,
of summed angle $\ge t_0/8$.

Keep movement $\le C_4/s$ in $w+p_*$ and $\le C_4$ additions
crossing each of $\partial_P U,\partial_P L$. Charge the whole
support and old assignments $\le C_4t/V$ in $w^L$. Markov retains
half the mass. For $U$ and global movement use the marginal bound,
charging removals to departures at row degree two. For $L$ sum
the joint bound over candidates using $\sum r_I=R'$.

Adjoining the original cells costs $\le2C_3$ old crossings, so
the union count grows by $\le2C_3+2C_4$. Allow unit global
movement to fix $C_4$ before $C_2$ (step bound times $C_4$),
then $C_3,C_2'$ and finally $s$. At creation $Q_0$ we have
$X(\partial_{Q_0}L)\le Cs$, since $|O\cap\partial_P L|\le C_2'+2C_3$
before installation, and $(X+Q_0)(w^L)\le Cts/V$. Both record
types have $T'=t_0,V'=V/t$ since the scaled directed packing costs
$\le Ct_0t/V$. Call the final matching and union $O_0,Z_0$,
initially $P,\varnothing$.

\paragraph{Ordinary selections.}
Process lists by increasing lower rate, in $K_0$ passes for
$r_I<Ar_0$ and one otherwise. With $U$ the union of $Z_0$ and
prior selections, choose $L=I\setminus U$ satisfying
\begin{align*}
b(I\cap U)&\le\varepsilon b_L,& X(\partial_P L)&\le Cr_L,\\
|O_0\cap\partial_P I|&\le Cr_L/r_0,&
d_{w^I}(P,O_0)&\le Cb_L/r_0 .
\end{align*}
Here $\varepsilon$ is sufficiently small of inverse basic size.
The second line discards arbitrarily little mass by the posted
price. For any prescribed basic count of selections so far,
$b(U)\le Ct/D$, $X(\partial_P U)\le Cr_L$ by rate order and
union of original cells. Thus the first line discards arbitrarily
little mass for large $D/t$, since extra boundaries sum to at
most $X(\partial_P U)$ and each cell has mass $\le t/D$.
Averaging by mass gives a cell useful for a fixed inverse basic
fraction of remaining tests. Greedy covering therefore needs
only a basic multiple of $\log(2q)$ choices per pass, fixing
the count in advance.

Post $u=w+\ind_{\partial_P Z_0}/r_0+
\sum_L(w^L/b_L+\ind_{\partial_P L}/r_L)$.
Then $(X+P)(u)\le C$ and $d_u(P,O_0)\le C/r_0$ by the same
union bound on cuts. We repeatedly use
\begin{equation}\label{cols}
|Q(L)\triangle O(L)|\le |(Q\triangle O)\cap\partial_P L|,
\quad X(\partial_Q L)\le X(\partial_P L)+2|P(L)\triangle Q(L)|.
\end{equation}
Each changed column contributes a crossing and has degree two.

Prepare all $r_L<AC_*s_1$ at $a=r_0$ with price $u$ and all rows
available. Internal witnesses lose at most $Cr_L$ to crossings
by \eqref{cols} and $\varepsilon V_Lb_L$ on omitted rows by the lift.
Write $B_1$ for the result, $Z$ for $Z_0$ together with selections
below $Ar_0$, and $U_i$ for the remaining selections in band $i$.
Summing movements and addition probabilities gives
\begin{align}
d_u(P,B_1)&\le C/r_0,&
\Pr[f\in B_1\setminus P]&\le CX_f/r_0,\label{sup:move}\\
b(Z)+\sum_i b(U_i)&\le Ct/D,&
X(\partial_P Z)+X(\partial_{B_1} Z)&\le Cs_1/A .\label{sup:z}
\end{align}
Indeed $Ar_0=s_1/A$ and each changed column costs two.

\paragraph{Permanent choices.}
Recover all permanent records at $B_1$. From each creation the
subsequent addition bounds give expected movement in any price
$z$ fixed then of at most $C(X+2Q_0)(z)/r_0$, charging losses by
row changes. Use $w^L$ and $\ind_{\partial_{Q_0}L}$ in
\eqref{sup:rec}. For tiny records these give scaled cost $O(C)$
and $O(C)$ changed columns. For ordinary records use the
preparation bounds and \eqref{cols}. Each row changes with
probability $\le C/r_0$. Use separate constants $M_{\rm perm}$,
$J_{\rm perm}$ for this recovery. Since $t/t_0\le2D_0$, we can
cover $Ct/t_0$ by $M_{\rm perm}$ before choosing $t_0$.
Take $t_0$, then $r_0$ large, with total loss $\le3/8$ by a union
bound at creation.
Stop failures without renormalizing.

Lemma~\ref{ch:packets} now gives one lazy law $\tau_i$ per band
at $B_1$ of energy $\ge2\alpha$ on its permanent tests and packet
price $\le Ct/m_{i-1}$. Keep its original support. Each nonempty
packet uses one region with probability $\le1/K_0$ per region.
Given any good total, a repetition has probability at most
$64\binom l2/K_0<1$ by Lemma~\ref{ch:choice}. Enumeration gives a
disjoint realization. Regions are disjoint across bands, so we can
install all choices at the end if $Z$ stays fixed.

\section{Protecting earlier gains}\label{sec:direct}
For $d\ge1$, stage $i$ goes from $B_i$ through preparations to
$A_i$, chooses totals, then implements band $i-1$ to reach $B_{i+1}$.
Stage one uses the initial correction and $B_2=A_1$. Store each
length-$l$ list at its reference. Write $a(i)=\max(1,i-1)$ and
$D_i=\mathrm{rows}\setminus(Z\cup\bigcup_{j<i}U_j)$.
\begin{center}
\begin{tabular}{lllll}
\toprule
Law & Reference & Allowed rows & Total chosen & Implemented\\
\midrule
Direct $\nu_i$ & $B_{a(i)}$ & $D_i$ & $i$, also $i+1$ if $i<d$ & $i+1$\\
Local $\sigma_i$ & $B_{a(i)}$ & blocks $L$ in $U_i$ & $i$ & $i+1$\\
Permanent $\tau_i$ & $B_1$ & regions in $Z$ & $i$ & end\\
\bottomrule
\end{tabular}
\end{center}
The second direct list repairs damage from later preparations.
When direct repair may fail, we limit this damage in advance.

\paragraph{Certificates.}\label{sec:certificates}
Set $\Xi=X+B_1$. Given a character and a basic number of cells,
seek a bipartite set with rows in $D'$ retaining $\beta_I$-mass
$\ge1-\epsilon$ in each cell, and a price covering internal
circuit angles and equal to one on the boundary.
\begin{lemma}\label{interior}
Suppose $\beta_I(D')\ge3/4$, $r_I\ge Cs/\epsilon$ and at some
matching $B$ both $\Xi(\partial_B D')$ and the directed value
on $D'$ under $\Xi$ are $\le s$. We can find such a certificate
of $\Xi$-cost $\le Cs$ independently of $B$, with cost factor
independent of $\epsilon$ and the rates.
\end{lemma}
\begin{proof}
Minimize $\Xi(p)$ over edge prices $p$ and vertex weights $y$
in $[0,1]$, with $y=0$ on rows outside $D'$. Require
\[
\E_{\beta_I}y\ge1-\epsilon/4,\quad
|y_u-y_v|\le p_{uv},\quad p(W)\ge y_v\ang{\chi(g(W))}
\]
for closed bipartite walks from $v$ with signed gains. Use shortest
paths with a group state to separate these constraints. Retain
vertices above a common threshold in $[1/4,1/2]$. Markov's
inequality for $1-y$ bounds the lost mass by $\epsilon/2$ per cell.
By integration some threshold cuts
capacity $\le4\Xi(p)$. Quadruple prices, cap at one and charge
one on the cut. Each retained walk now pays its angle, since
its starting weight was at least $1/4$ and an edge reaching the
cap suffices by itself.

To bound the optimum, use $B$ and dual lengths of cost $\le s$
covering directed angles. Apply Lemma~\ref{angular-transfer-diamcut}
at radius $10^{-3}$ in reverse topological order. Prefix cuts
cost $\le Cs$ by balance since exits use deleted or domain edges.
Routing forces the lighter $\beta_I$-side to have mass $\le Cs/r_I$.
Thus the component bringing a prefix to half carries mass
$\ge1-\epsilon/4$. Take $y$ to indicate the union of those
components with their $B$ columns. Charge one for each component
cut (two prefix cuts), and internally charge the phase residual
in \eqref{portal-protection-eq:potential} for relative labels.
Summed height differences cost at most the boundary by balance.
Potentials cancel on internal walks and exits pay one.
\end{proof}

Let $W_i$ denote directed value at $B_{a(i)}$ on $D_i$ under
$\Xi$. At $B=B_{a(i)},B_{i+1}$ we verify below
\begin{equation}\label{domain}
\Xi(\partial_B D_i)\le C(s_1/A+s_{i-1})\le\delta_*s_i
\qquad(s_0=0).
\end{equation}
For small inverse basic $\delta_*$, every direct test has
$W_i\ge\delta_*s_i$. Some useful cell retains mass $\ge3/4$
in $D_i$ by \eqref{sup:z} and disjointness. If $W_i$ were smaller, a certificate
at $s=\delta_*s_i$ would bound its value by
$C\delta_*s_i+\epsilon Vb(I)$, charging exterior circuits by the lift.
This contradicts usefulness for small $\epsilon,\delta_*$ since
$Vb(I)=tr_I\ge ts_i$.

\paragraph{Advance prices.}
Prepare each remaining selection at the unique stage $j+1$
with $a=C_*s_j$, $Aa\le r_L<ARa$. This precedes storage since
$AC_*\ge R^2$, $r_L<s_i$ in band $i$. Including startup,
$At\le t'_L\le T_*:=t\max(C_*A^3,AR)$ for local records.

At $B_1$ run the program for $[L_0]\Omega_j$ with $D'=D_j$,
$s=s_j$, tolerance $\varepsilon/h$ and the cells of these
preparations. Each loses mass $\le\varepsilon$ to trimming.
By Lemma~\ref{interior} the cost threshold $Cs_j$ accepts every
weak test ($W_j<\delta_*s_j$), whatever the later reference.
Save certificates $(H_\psi,p_\psi)$ for a maximal dissociated
subset of accepted tests. With empty sums zero set
\[
p_j=s_j^{-1}\sum_\psi p_\psi^{D_j},\quad p'=\sum_j p_j,\quad
z_i=w+\sum_{L:\,i(L)\ge i}
(w^L/b_L+\ind_{\partial_P L}/r_L)+r_0^{-1}\sum_{j>i}p_j ,
\]
using only local selections. Then $\Xi(p')\le C$ since fewer
than $h$ certificates suffice per band. These prices are now fixed
throughout the continuation from $B_1$.

At $Q=B_{j+1}$ we have $p_j(Q)\le C$ as verified below.
Keep rows $E$ whose two $Q$ endpoints lie in every saved set,
using $D_j$ for an empty family. Each set has $X$-boundary
$\le Cs_j$. Outgoing crossings of $Q$ pay $s_j p_j$ and the
imbalance is bounded by crossings of $B_1$. Thus trimming the
intersection to full pairs loses $\le Cs_j$ vertices, giving
$X(\partial_Q E)\le Cs_j$. Prepare inside $E$. On $L\cap E$
crossings cost $\le C(r_L+s_j)$ by \eqref{cols} and the movement
bounds below, circuits lost outside before trimming cost
$\le2\varepsilon V_L b_L$ by the lift, and trimming costs $\le Cs_j$
by unit capacities. Thus sufficient value remains. For weak tests
split the change into internal circuits and sum the certificates
in a signed representation to obtain
\begin{equation}\label{prep}
\ang{\chi(g(A_{j+1})-g(Q))}\le s_j d_{p_j}(Q,A_{j+1})
\le C/C_*\le1/25 .
\end{equation}
Without preparations take $A_{j+1}=Q$.

\paragraph{Storage.}
Apply Lemma~\ref{ch:packets} to tests in $[L_1]\Omega_i$ of
$W_i\ge\delta_*s_i$, dividing packings by the degree of $\Xi$.
Since $(\Xi+B_{a(i)})(z_i)\le C$, direct price in $z_i$ and
row probabilities are $\le C/s_i$. Apply it also to recovered
local records by \eqref{sup:rec}, obtaining price $\le C/m_{i-1}$
in $w$ and row probabilities $\le C/(At)$, with $C$ depending
on $J$. Both laws have energy $\ge2\alpha$ on their requests.
Use the empty packet for no requests.

\section{The initial correction}\label{unit:anchor-bridge}
At $B=B_1$ protect $U=Z\cup U_1\cup U_2$ (missing sets are empty).
By \eqref{sup:move}--\eqref{sup:z}, $X(w^U)\le Ct/D$.
The posted prices satisfy $\ind_{\partial_P U}\le Cs_2u$
and $X(u+p')+p'(B)\le C$, hence $X(\partial_P U)\le Cs_2$.
For $d=0$ use $B=P$, $U=\varnothing$, $u=w$, $p'=0$.
The later gain calculation specifies a shift $\Delta$ represented by
matching differences of total $w$-price $\le2/r_0$.

\begin{lemma}\label{anchor-bridge-main}
Outside probability $\eta$ at startup we can choose $A_1$ fixing
$U$, with probability $\le\kappa_0$ of changing any row and surely
\[
d_u(B,A_1)\le C/r_0,\qquad d_{p'}(B,A_1)\le1,\qquad
\ang{\chi(k-g(A_1)-\Delta)}\le1/20\quad(\chi\in\Omega_0).
\]
Take $r_0\le T$ and fix the polylogarithmic ratios $T/r_0,s_2/r_0$
and inverse polylogarithms $\eta,\kappa_0$ before taking $T$ large
and $\gamma$ small.
\end{lemma}
\begin{proof}
On physical arcs at $P$ add the reference price in each row
(written $\widehat w$, etc.) and subtract reference labels,
using zero on dummies. Write $R_P$ for the relative real labels
and $c$ for the relative lifts of a maximal dissociated family
$(\psi_i)$ in $\Omega_0$. Thus $\|R_P\|_2\le C\widehat w$ and
$\|c\|_2\le CT\widehat w$ edgewise.

\paragraph{A fractional request.}
Keep only supply cycles of $y$ outside $U$, obtaining $y'$.
The lost price is at most $CX(w^U)+2X(\partial_P U)\gamma/T$
by charging internal and crossing cycles separately. For large
$D/t$ then small $\gamma$, the real images of subpackings still
contain a ball about zero in $E_0$ of inverse basic radius,
by the support function bound. For $\chi=\sum a_i\psi_i$,
$\|a\|_1\le L=10^{10}h^6$, $a$ integral, the angular loss is at
most $CLT$ times the lost price. Thus outside $\mathcal L$
the remaining value is $\ge T/(12h^2)$.

Set $v=k-g(B)-\Delta$, $b=R(P)-R(B)-R(\Delta)$.
Then $\|b\|_2\le C/r_0$ and for $\chi\in\mathcal L$,
$\ang{\chi(v)-\langle\xi_\chi,b\rangle}\le3/1000$.
Indeed the residual equals
$\langle\xi_\chi,R(x-P)\rangle$ modulo one by the reduction.
For these frequencies $a^\top c(C)=\langle\xi_\chi,R_P(C)\rangle$
on supply cycles, since the residues agree and the sum of
absolute values is at most $C(L+1)\gamma<1$.

Take $Y^0=(1200h^6/T)y'$ and choose $Y^1\le(C/r_0)y'$ making
$R_P(Y^0+Y^1)=b$ by the ball. The symmetric sum of segments
$[-Y_C^0,Y_C^0]c(C)$ has support $\ge100h^4$ on the other
frequencies. Lemma~\ref{zonotope-bands-lem:cover} at target
$(\psi_i(v))_i-c(Y^0+Y^1)$ gives $Y\le2Y^0+Y^1$ with
$\ang{c_i(Y)-\psi_i(v)}\le1/(100h)$. Find such a request off
$U$ under the fixed supply $F=(C_F/r_0)y$ by linear programming
over integer translates of magnitude $\le1+CT/r_0$.

\paragraph{Insertion.}
Normalize the successful startup law (factor $\le8/5$).
Its old packet $O=B\setminus P$ has marginals $o\le CX/r_0$
by \eqref{sup:move}, as does $F$. Scale $z=r_0\widehat w/C_z$
so $z(O),z(F)\le1$. Choose $1\le J=O(CT/r_0)$ with
$\|c\|_2\le Jz$. For $\epsilon=(1000hJ)^{-1}$ put
$z_O=z+\lambda r_0\widehat u+\widehat{p'}$ with
$\lambda=\epsilon/C_1$. For large basic $C_1$ then large $r_0$,
added lengths cost $\le\epsilon/200$ on $F,o$ by the marginal
bounds and $P\le X$, and $\le C$ on $O$ by \eqref{sup:move}
and $d_{p'}(P,B)\le C$.

Apply Lemma~\ref{shadow-cells-th:main} with labels
\[
\left(c_e/J,\ (1-2O_e)\lambda r_0\widehat u_e,\
(1-2O_e)\widehat{p'}_e\right).
\]
Their norms are at most $z_O(e)$. The cut term in $u$ gives
boundary cost at least $\sigma=\lambda r_0/(Cs_2)$, and the request
avoids $U$. Choose $\kappa\le\kappa_0$ small enough. Old and supply
loads are $\le C/r_0$ and supply cycles have $z$-length $\le\gamma$,
so large $T$ and small $\gamma$ suffice.

Each movement coordinate has target of magnitude at most
$\epsilon/100$ and error at most $\epsilon$. The relative prices
pay for changed assignments, including a return to a dummy.
Thus $d_u(B,A_1)\le2\epsilon/(\lambda r_0)$ and
$d_{p'}(B,A_1)\le2\epsilon\le1$. Signed sums of the first coordinates
give angular error at most $1/100+hJ\epsilon<1/20$.
\end{proof}

\section{The algorithm and its proof}\label{sec:gains}
At storage recover local records and fix centers and translations
by Lemmas~\ref{ch:choice}
and~\ref{ker:main}. Use relative lifts of a maximal dissociated
subset of $\Omega_{i+1}$, scale $m_{i+1}$ and accuracy $e_0/h$,
giving error $\le e_0$ on $\Omega_{i+1}$ by signed addition.
Both the changes and center plus translation representations cost
\begin{equation}\label{cost}
F_d/s_i\ \text{in }z_i\ \text{(direct)},\qquad
F_c/m_{i-1}\ \text{in }w\ \text{(local)} .
\end{equation}
Indeed fresh lengths are bounded by $C m_{i+1}/s_i$ and
$C m_{i+1}/m_{i-1}$. The cost multiplier is independent of
these bounds and the old budgets. Thus $F_d$ can be fixed before
$C_*$ and $F_c$ after $J$ but before $R,t,D,A$.

\paragraph{Counting pending gains.}
To the matching sum add every pending list at its chosen total
or, until chosen, its center. Include one translation per pending
call. Denote the result by $S$. Each implementation replaces
its pending terms by the actual gain. When choosing totals use
target $k-S$ plus the centers being replaced.

At $B_1$ store bands one and two when present and all permanent lists.
The pending terms cost $\le2F_d/s_1+2F_c/m_0+Ct/m_0\le2/r_0$
in $w$. Use their sum as $\Delta$ in Lemma~\ref{anchor-bridge-main}.
Thus $k-S$ has angle $\le1/20$ on $\Omega_0$, also for $d=0$.

At the end of stage $i$ we require $\ang{\chi(k-S)}\le3e_0$
on $\Omega_i$. For $i>1$ store band $i+1$ if present and
prepare $A_i$. On weak tests in $[L_0]\Omega_{i-1}$ the angle is
$\le3L_0e_0+1/25+L_0(F_dD+F_c)/R<1/10$ by induction,
\eqref{prep} and \eqref{cost} with lift bound $m_{i-1}w$.
All other coarse tests have direct energy. Lemma~\ref{ch:choice}
therefore chooses the second direct total of band $i-1$ to bring
the angle to $\le1/40$ on $\Omega_{i-1}$.

For every $i=1,\ldots,d$ now choose the first direct, local and
permanent totals of band $i$ together. The exceptional tests
$\Omega_{i-1}$ satisfy the preceding or initial bound. Each
remaining fine test has energy in one law, so the lemma gives
error $\le e_0$ on $\Omega_i$. For $i>1$ implement both direct
lists of band $i-1$ together, then its local list. This adds
$\le2e_0$ error, proving the invariant. Finally implement band
$d$ and install permanent choices exactly. All angles are
$\le5e_0$. A nonzero coordinate would have a multiple of its
coordinate character of angle $\ge1/3$, proving equality.

\subsection{Verifying the calls}\label{sec:checks}
Expose only totals until implementation. Group descendants by
storage node, drawing lists independently given their totals.
Give stopped branches empty old packets and independent reference
inputs, ignoring outputs. Regroup after the direct call, which
knows the local total but not the packets. Conditional change
bounds count success and change jointly.

\paragraph{Movement.}
Preparations monitor $w$, the cuts in $u$, its local prices
through each local call and $p_j$ through the preparation at
stage $j+1$. Direct calls pay $z_i$. Local calls preserve block
columns, later direct calls avoid expired blocks, and all fix
$Z$ until installation. Add \eqref{sup:move}, $C/r_0$ initially,
$C/a$ per preparation and \eqref{cost}. By \eqref{cols} at any
entry $Q$,
$|P(L)\triangle Q(L)|\le Cr_L/r_0$ throughout and
$d_{w^L}(P,Q)\le Cb_L/r_0$ until the local call.
Summing on earlier selections using $r_L<s_j$ in band $j$
and \eqref{sup:z} on $Z$ gives \eqref{domain} (use the column
estimate twice for the $B_1$ term).

Until preparation for $j$, local calls avoid $D_j$. Initial,
direct and preparation costs in $p_j$ are respectively $\le1$,
$\le\sum_{v<j}r_0 F_d/s_v\le2F_d/A^2\le1$ and
$\le\sum_{k=1}^j C/(C_*s_k)\le1$. Hence $p_j(B_{j+1})\le C$
and $(\Xi+B_{a(i)})(z_i)\le C$. Allow these three units per
$p_j$ and one extra in other monitored prices to fix entry
bounds inductively, taking $r_0$ large last.

\paragraph{Recovery and old inputs.}
From creation at $a=C_*s_j$ until recovery the earliest intervening
direct index is $j$. Thus reciprocal rates sum to $\le C(1+C_*)/a$.
For startup use $a=r_0$ including the initial correction. Apply the
movement estimates from creation, using $V_L b_L/a=t'_L$ for
price and $r_L/a=t'_L/t$ for columns. This proves the first two
bounds of \eqref{sup:rec}.

From storage to implementation the earliest direct index is
$\max(1,i-2)$. Include call $i$ for local blocks. Earlier local
calls are exterior. The initial correction intervenes only for
$i\le2$, fixes those local blocks and pays $z_i\le u+p'/r_0$
at cost $C/r_0$. Since earlier $z_v\ge z_i$ and $s_2/r_0=A^2R$,
relevant movement is $\le CF/s_i$ with $F=R^2$ locally and
$F=R^2+A^2R$ directly. Thus crossings total $\le CF$ by
\eqref{cols} and $r_L<s_i$ on local or excluded sets.
Old internal length is $\le Cm_{i+1}F/s_i=CDR^2F$ by charging
both assignments of each changed row. In both intervals add
the conditional row bounds for initial correction, preparations
and direct calls. Resetting stopped histories can only help.

\subsection{Parameters and running time}\label{sec:end}
\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Use uniform bounds on $p,K/T$. First fix $m_0/T$, the parameters
of Lemma~\ref{ch:choice} and $K_0$. List and record counts
and the number of bands give a basic bound $H_*$ on operations
per history. Fix $\eta$ with $H_*\eta\le1/16$, the trimming and
certificate tolerances and startup cost bounds.

Choose $\delta_*,F_d$, then $C_*$ large for the interior cut
and \eqref{prep}. Fix $M,J,F_c$ for local recovery and calls.
Choose $D_0$, then $M_{\rm perm},J_{\rm perm}$ and finally $t_0$
large for startup and $t\ge256J$.
Take $D$ large compared with $t,m_0/T$ for the discarded mass,
initial correction and $r_0\le T$, with $D\ge2F_c+Ct$.
Take $R\ge100L_0\max(F_dD,F_c)$ large for \eqref{domain}.

Local budgets are independent of $A$. In Lemma~\ref{ker:main}
use its local parameter $A=1$ to fix old tolerance $\rho_c$,
then fresh tolerance. Choose the global $A\ge\max(D,R^2)$ large
for $A^2\ge2F_d$, fresh load $Cl/(At)$, \eqref{domain} and
Lemma~\ref{interior}.
In direct calls use divisor $A_*\ge4H_*\max((JT_*)^{1000},1/\rho_c)$
in place of the lemma's $A$. Fix common old tolerance $\rho\le1$,
then fresh tolerance. With $\kappa_0\le\rho/A_*$ the direct calls
and initial correction fit all row budgets, including $\rho$.

Increase $T$ until $r_0$ meets the preparation bound $(CT_*)^c$,
remaining row and movement bounds, fresh bound $Cl/s_1$ and
Lemma~\ref{anchor-bridge-main}. Choose $\gamma$ small, then the
reduction's $U$ large also for the cuts in Section~\ref{sup:lists}.
Only a fixed number of polynomial compositions are used.

Charge each failure allowance times its storage or creation node
mass. At each step the nodes are disjoint. Startup leaves mass
$\ge5/8$, subsequent losses are $\le1/16$. Keep the full startup
law through recovery. After using a later call's joint conclusions,
reduce support per history preserving success mass and successful
addition marginals, hence row probabilities. Keep all data on
retained outcomes. Round transition masses down on a dyadic grid
losing at most $1/(16H_*)$ per step, stopping on the deficit.
This preserves the conditional upper bounds and positive final mass.

Enumerate test sums in $q^{O(L_1+1)}$ time, tracking group states
in closed-walk programs. Take the first admissible good totals by
Lemma~\ref{ch:choice} and enumerate permanent draws on their original
support. By Lemma~\ref{ker:main} the rounding bounds are independent
of the earlier tree size. Thus supports are quasipolynomial, grid
exponents and depth polylogarithmic. Including the reduction, bit
cost is $\exp((\log(2N))^{O(1)})$. Check integer quotas and return
a surviving terminal matching.
\end{proof}

\end{document}